\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp thresholds for five-colour cube assemblies},pdfauthor={Jason Davies}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\col}{\{0,1,2,3,4\}}

\title{Sharp thresholds for five-colour cube assemblies}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{November 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the least pool sizes guaranteeing a frame or a complete
$a\times b\times c$ box from unit cubes whose faces use all five colours
of a fixed palette, for every $a,b,c\ge2$. Proper rotations are allowed;
the target has monochromatic exterior faces using all five colours.
The frame threshold is $\max\{15,4(a+b+c)-16,2(a+b+c)+1\}$, and the
complete-box threshold is $\max\{abc,15,2(a+b+c)+1\}$.
The proof combines a certified fifteen-cube corner theorem with elementary
Hall arguments and a uniform three-variety obstruction. It completes the
five-colour frame column left open by Berkove, Eickemeyer and Schulman
(2018). All threshold statements are formalised in Lean. A fixed-size flow
formulation decides feasibility and constructs assemblies in time linear
in the explicit source list. We also determine the corner thresholds when the
number of source varieties is bounded, and classify all fourteen-cube
obstructions into 56 classes under common colour relabelling and simultaneous
reflection, described by three structural forms. The minimum size of a
collection capable of reproducing every $2\times2\times2$ target is also fifteen.
\end{abstract}
\noindent\small\textit{AI transparency.} The closing disclosure describes the AI
contributions; Section~\ref{sec:formal} states the formal verification scope.
\normalsize

\section{Introduction}
MacMahon's coloured-cube puzzles~\cite{MacMahon} ask when a collection of
face-coloured cubes can form a larger cube with monochromatic exterior
faces. Here every source and target uses all five colours of a fixed
palette. Proper rotations identify varieties; reflections are not allowed
as moves. Collections may contain repeated varieties, and touching interior
faces need not have equal colours.
For $a,b,c\ge2$, a \emph{frame} consists of the eight corners and the
noncorner positions on the twelve edges of an $a\times b\times c$ box.
It has $L=4(a+b+c)-16$ positions. Write $F_5(a,b,c)$ for the least pool
size guaranteeing a frame and $G_5(a,b,c)$ for the least pool size
guaranteeing a complete box. An assembly may use a subset of the pool;
its target colouring may depend on the collection.

\begin{theorem}[All cuboid thresholds]\label{thm:all-boxes}
For every integer $a,b,c\ge2$,
\[
 \begin{aligned}
 F_5(a,b,c)&=\max\{15,4(a+b+c)-16,2(a+b+c)+1\},\\
 G_5(a,b,c)&=\max\{abc,15,2(a+b+c)+1\}.
 \end{aligned}
\]
\end{theorem}
The three frame terms have separate explanations: $15$ comes from the
fourteen-cube corner obstruction, $4(a+b+c)-16$ counts frame positions,
and $2(a+b+c)+1$ comes from a uniform failing collection of size $2(a+b+c)$.
Completion gives the conceptual relation
\[
 G_5(a,b,c)=\max\{abc,F_5(a,b,c)\}:
\]
once a frame is built, arbitrary unused sources fill the remaining positions,
each of which exposes at most one face.
The frame threshold depends only on the sum $s=a+b+c$: it is $15$ for
$s=6,7$, $17$ for $s=8$, and the frame's own cardinality $4s-16$ for
$s\ge9$. Up to permuting sides, only three complete boxes can require
spare sources: $2\times2\times2$, $2\times2\times3$, and
$2\times2\times4$, whose thresholds are $15,15,17$.
The distinction between the two thresholds matters: a $2\times3\times3$
frame has sixteen positions and needs seventeen available sources,
whereas its complete box uses any eighteen sources without spares.
Table~\ref{tab:small-boxes} lists the smallest shapes. For $s\ge9$,
$F_5=L$ and $G_5=abc$.
\begin{table}[ht]
\centering
\small
\begin{tabular}{c c c c c c}
\toprule
Box & $s$ & Frame positions & $F_5$ & Volume & $G_5$\\
\midrule
$2\times2\times2$ & 6 & 8 & \textbf{15} & 8 & \textbf{15}\\
$2\times2\times3$ & 7 & 12 & \textbf{15} & 12 & \textbf{15}\\
$2\times2\times4$ & 8 & 16 & \textbf{17} & 16 & \textbf{17}\\
$2\times3\times3$ & 8 & 16 & \textbf{17} & 18 & 18\\
$2\times2\times5$ & 9 & 20 & 20 & 20 & 20\\
$2\times3\times4$ & 9 & 20 & 20 & 24 & 24\\
$3\times3\times3$ & 9 & 20 & 20 & 27 & 27\\
\bottomrule
\end{tabular}
\caption{Thresholds for the smallest boxes. A bold entry exceeds the number
of positions: some collections with no spare sources fail.}
\label{tab:small-boxes}
\end{table}

For ordinary cubes, abbreviate $F_5(n)=F_5(n,n,n)$ and
$G_5(n)=G_5(n,n,n)$. The classification immediately gives the following.
\begin{corollary}[Ordinary cubes]\label{thm:frames}\label{thm:complete}
\[
 F_5(n)=\begin{cases}15,&n=2,\\12n-16,&n\ge3,\end{cases}
 \qquad G_5(n)=\max\{n^3,15\}\quad(n\ge2).
\]
In particular, any twenty sources form the frame of a $3\times3\times3$ cube, and any 27 form a
complete $3\times3\times3$ cube.
\end{corollary}

Berkove, Eickemeyer and Schulman~\cite[Section 8, Table 7]{BES} record
frame thresholds for palettes of two to six colours, leaving the
five-colour column open. Table~\ref{tab:palette-thresholds} inserts the
values proved here; the cuboid classification goes beyond that table.
\begin{table}[ht]
\centering
\small
\begin{tabular}{c c c c c c}
\toprule
Side length & 2 colours & 3 colours & 4 colours & \textbf{5 colours} & 6 colours\\
\midrule
$n=2$ & 11 & 23 & 11 & \textbf{15} & 24\\
$n=3$ & 20 & 35 & 20 & \textbf{20} & 24\\
$n\ge4$ & $12n-16$ & $16n-17$ & $12n-16$ & $\boldsymbol{12n-16}$ & $12n-16$\\
\bottomrule
\end{tabular}
\caption{Cube-frame thresholds. The five-colour column is proved here;
other columns are as recorded in~\cite[Table 7]{BES}.}
\label{tab:palette-thresholds}
\end{table}

We first prove the corner threshold independently of the extensions.
Write $N_5=F_5(2)=G_5(2)$.
\begin{theorem}[Corner threshold]\label{thm:main}
$N_5=15$.
\end{theorem}
An elementary fourteen-cube obstruction proves the lower bound.
For the upper bound, Hall deficiencies and symmetry reduce hypothetical
counterexamples to finite problems, excluded by interval certificates
(Sections~\ref{sec:cases}--\ref{sec:certificates}).
For cuboids, Lemma~\ref{lem:eight-common-missing} builds corners from eight
sources lacking a common pair and any three others. This lets the proof
choose targets avoiding scarce edge requirements; compatibility bounds then
complete the Hall argument (Sections~\ref{sec:frames}--\ref{sec:boxes}).
These cuboid deductions need no further interval certificates.
Sections~\ref{sec:construction}--\ref{sec:universal} give the construction
algorithm, support thresholds, extremal obstructions and minimum universal
corner collections. The complete extremal classification in
Section~\ref{sec:classification14} has its own certificate computation and
yields a short deletion proof of the corner threshold. The universal minimum
has an independent elementary proof. Section~\ref{sec:formal} describes the
verification scope.

The side-length restriction is substantive. With a side of length one,
a source can meet two opposite exterior faces and expose four or more
faces at once. The corner-and-edge model and the completion by arbitrary
unused cubes then need replacement.

The accompanying repository contains the certificates, programs,
geometric audits and Lean sources.\footnote{The proof artifact is pinned to
\href{https://github.com/jasondavies/five-colour-cubes/tree/c4bd4efc20472049b7492589d8c86b573b32e0a0}{Git commit \texttt{c4bd4efc2047}}.
Appendix~\ref{app:reproduction} gives the full identifier, certificate checksum
and reproduction commands.}

The companion paper~\cite{FourToThree} considers four-colour sources and
targets using exactly three colours. It gives the sharp frame threshold
$16n-3$ for every side length $n\ge2$, with a classification of the largest
failing collections. The two developments share the palette-independent
geometry in the \texttt{colour-\allowbreak cubes-\allowbreak core} library~\cite{ColourCubes};
neither threshold theorem is used to prove the other.

\section{Geometry and Hall deficiencies}\label{sec:model}
Represent a cube by its colours on the faces
$(+x,-x,+y,-y,+z,-z)$ in a right-handed coordinate frame. A five-colour cube
has one repeated colour. There are 75 varieties: for each repeated colour,
three have its two faces opposite and twelve have them adjacent. In the
opposite case, the other four colours form two opposite pairs, giving three
possibilities. In the adjacent case, fix the two equal faces; the 24 orders
of the other colours are identified in pairs by the rotation exchanging
those equal faces. Thus there are 15 opposite-repeat varieties and 60
adjacent-repeat varieties. Each class is one orbit under colour permutations.

A corner type is the ordered triple of its incident face colours, modulo
cyclic permutation. Order the outward face normals positively, equivalently
read the triple counterclockwise from outside along the body diagonal.
This reverses the clockwise convention in~\cite{BES}, consistently on every
cube, and therefore preserves all matching and containment relations.
Repeated occurrences of a corner type are retained as distinct target
positions.

\begin{lemma}[Corner--rotation correspondence]\label{lem:corner}
A source cube fits a target corner by a proper rotation if and only if it
has the same cyclic corner type at some corner.
\end{lemma}
\begin{proof}
A proper rotation preserves the orientation of a corner frame, so it induces
a cyclic permutation of its three outward faces. Conversely, any two
positively oriented corner frames, with a prescribed cyclic alignment,
are related by a determinant-positive signed permutation of the coordinate
axes. This is a proper rotation of the cube.
\end{proof}
The palette-independent Lean version of this lemma is reused from the
shared \texttt{colour-\allowbreak cubes-\allowbreak core} library~\cite{ColourCubes}.

Fix a target $T$. Form a bipartite graph whose left vertices are its eight
corner positions and whose right vertices are the individual source copies.
A copy is adjacent to a position when it fits there. A matching covering
the eight positions is exactly a solution: each chosen copy can be rotated
independently, since interior faces are unrestricted. By Hall's
theorem~\cite{Hall}, failure is equivalent to a nonempty set $D$ of target
positions having fewer than $|D|$ neighbouring copies.

Index the varieties by $i=1,\ldots,75$, and let $x_i$ be their multiplicities.
For a set $S$ of varieties, write $x(S)=\sum_{i\in S}x_i$.
Let $N_T(D)$ be the varieties fitting at least one position of $D$.
The 255 nonempty choices of $D$ give 19,125 cuts across the 75 targets.
Failure of $T$ is equivalent to the existence of a cut
\begin{equation}\label{eq:hall}
  x(N_T(D))\le |D|-1,\qquad \varnothing\ne D\subseteq\{1,\ldots,8\}.
\end{equation}

\section{An elementary fourteen-cube obstruction}\label{sec:lower}
Consider four copies of $A$, five of $B$, and five of $C$, where
\[
 A=(0,0,1,2,3,4),\quad B=(0,1,2,3,2,4),\quad C=(0,3,1,2,4,1).
\]
Their corner types are shown below. Triples denote cyclic classes; the last
column counts positions whose type occurs in neither of the other varieties.
\begin{center}
\begin{tabular}{clc}
\toprule
Variety & Corner types & Private positions\\
\midrule
$A$ & $013,014,023,024,031,032,041,042$ & 5\\
$B$ & $022,023,034,042,122,124,132,143$ & 6\\
$C$ & $011,014,021,042,113,123,134,243$ & 6\\
\bottomrule
\end{tabular}
\end{center}
\begin{lemma}\label{lem:lower}
The collection $4A+5B+5C$ has no five-colour solution.
\end{lemma}
\begin{proof}
A solvable target must have every corner type in the displayed union.
Its only two-colour types are $022,122,011,113$. An adjacent-repeat target
therefore repeats either colour 2, with types $022,122$, or colour 1,
with types $011,113$. In either case these two corners determine the colours
on the faces at the ends of the repeated-colour edge. The two orders of the
remaining colours give a mirror pair: $B$ and its mirror, or $C$ and its
mirror. The mirror of $B$ requires $043$, and the mirror of $C$ requires
$012$; both types are absent. Only $B,C$ remain.

An opposite-repeat target requires both cyclic orientations of each corner
triple. The unordered triples with both orientations in the union are
\[
  013,014,023,024,123,134.
\]
If its repeated colour is $r$, delete $r$ from the four triples containing
it. The remaining pairs must form a $K_{2,2}$ on the other four colours:
choose one face from each of their two opposite pairs. Colours 2 and 4
occur in fewer than four listed triples. For $r=1$ or $r=3$, the four pairs
have degree sequence $(3,2,2,1)$, so do not form $K_{2,2}$. For $r=0$, the
pairs are $13,14,23,24$, forcing opposite pairs $\{1,2\}$ and $\{3,4\}$.
This is $A$.

Thus only $A,B,C$ can be targets. Their private positions require respectively
at least five, six and six copies of the corresponding variety, exceeding
the available four, five and five copies (Figure~\ref{fig:obstruction}).
None is solvable.
\end{proof}

\begin{figure}[ht]
\centering
\input{obstruction-figure}
\caption{The fourteen-cube obstruction $4A+5B+5C$. Each net has $+x$ at its
centre. Corner types are read counterclockwise from outside; the
highlighted corner types occur on neither of the other two displayed varieties.
A target of variety $X$ has
these private positions, and only copies of $X$ fit them.}
\label{fig:obstruction}
\end{figure}

\section{Reduction to finite problems}\label{sec:cases}
Eight copies of any variety solve that variety, so a solution-free collection
has every multiplicity at most seven. Suppose such a collection has size 15.

\begin{lemma}[Anchored Hall cover]\label{lem:anchor}
Suppose a collection contains $m$ copies of a variety $A$ and does not solve
$A$. There is a set $K$ of its target positions such that
\begin{equation}\label{eq:anchor}
 |K|\le 7-m,\qquad
 \#\{\text{other copies fitting some position outside }K\}
       \le 7-m-|K|.
\end{equation}
Conversely, such a set certifies failure of target $A$.
\end{lemma}
\begin{proof}
Apply~\eqref{eq:hall} to $A$ and put $K=D^c$. Every copy of $A$ is a
neighbour of the nonempty set $D$. Subtract these $m$ copies from the bound
$|D|-1=7-|K|$. The converse is the same Hall inequality read backwards.
\end{proof}

First suppose the maximum multiplicity $m$ is at least two. Choose an
adjacent-repeat anchor attaining $m$ if possible; otherwise choose an
opposite-repeat anchor attaining $m$. In the latter case all adjacent-repeat
multiplicities are at most $m-1$. Relabel the colours to send the anchor to
a fixed representative of its orbit.

For each cover $K$ in Lemma~\ref{lem:anchor}, put
\[
 S(K)=N_A(K^c)\setminus\{A\},\qquad b(K)=7-m-|K|.
\]
Write $S=S(K)$ and $b=b(K)$. The case has
$x_A=m$, $x(S)\le b$, and the multiplicity bounds just described.
Additional upper bounds use two-variety solutions, for each variety $V\ne A$.
If $j$ copies of $A$
and $8-j$ copies of $V$ build a target, with $j\le m$, then
$x_V\le 7-j$ in a solution-free collection. These tests are finite:
the two varieties must cover all eight target positions, $A$ must fit at
least $j$, and $V$ at least $8-j$. They are also sufficient: at most $j$
positions are unavailable to $V$,
and all of them are available to $A$. Assign these to $A$, extend the
assignment to $j$ positions that $A$ fits, and assign the remaining
$8-j$ positions to $V$.

Colour permutations and simultaneous reflection of the entire collection
preserve solvability. This action has $2\cdot5!=240$ elements; its anchor
stabilisers have orders $240/15=16$ and $240/60=4$ for opposite-repeat and
adjacent-repeat varieties, respectively. First identify equal pairs $(S(K),b(K))$, even when
they arise from inequivalent position subsets $K$; then retain one
representative per orbit of these pairs under the anchor stabiliser.
The counts below refer to these constraint pairs. Transporting a cover
also transports its constrained varieties, budget and multiplicities, so
no counterexample is lost. Global reflection transports the whole
collection; individual cubes still move only by proper rotations.
The repeated-variety cases give 244 constraint orbits; the breakdown is in
Appendix~\ref{app:verification}.

For distinct collections a different choice of anchor reduces the count.
\begin{lemma}[Shared two-colour corner]\label{lem:shared}
Among eleven adjacent-repeat cubes, two share a two-colour corner type.
If a distinct collection contains such a pair and one member is chosen as
anchor, the set consisting of its two two-colour positions is not
Hall-deficient.
\end{lemma}
\begin{proof}
Each adjacent-repeat cube with repeated colour $r$ has exactly two such
types, $rrx$ and $rry$, with $x\ne y$. There are only $5\cdot4=20$ types $rrx$. Eleven cubes contribute
22 incidences, so two cubes share a type. For the two characteristic positions
of the chosen anchor, the anchor itself and the other cube are two distinct
neighbours. Their neighbourhood therefore has size at least two.
\end{proof}
If an opposite-repeat variety is present, choose it as anchor; this gives
31 constraint orbits with every multiplicity at most one. Otherwise use
Lemma~\ref{lem:shared} to choose an adjacent-repeat anchor. Omit the cover
complementary to its two characteristic positions and set all opposite-repeat
capacities to zero. Its stabiliser preserves these positions, so the omission
is compatible with the orbit reduction. It removes one of the 83
adjacent-repeat constraint orbits, leaving 82 further cases.

A \emph{root case} is an integer feasibility problem specified by an anchor
multiplicity, coordinate bounds and an anchored Hall budget.

\begin{proposition}\label{prop:cover}
Every solution-free fifteen-cube collection is carried by colour relabelling
and, if needed, global reflection into one of the 357 exported root cases.
\end{proposition}
\begin{proof}
The preceding arguments cover repeated and distinct collections. The finite
catalogue, two-variety bounds and coverage of all anchor-cover orbits are
checked from physical rotations by the accompanying audit. It regenerates
rotations from quarter turns, separately from the signed-axis permutations
used by the case generator, and checks every exported bound and every cover
orbit. The resulting counts are
\[
  244+31+82=357.
\]
The cases need not be disjoint; completeness of the cover is what is required.
\end{proof}

Each root specifies an anchor $A$ of multiplicity $m$, coordinate bounds
$\ell,u$, a set $S$ of non-anchor varieties and a budget $b$.
The bounds fix $\ell_A=u_A=m$, with $\ell_i=0$ for $i\ne A$.
A vector $x\in\mathbb Z_{\ge0}^{75}$ is \emph{admissible} for this root if
\begin{equation}\label{eq:admissible}
\begin{gathered}
 \ell\le x\le u,\qquad \sum_{i=1}^{75}x_i=15,\qquad x(S)\le b,\\
 \text{for every target }T\text{, there is }\varnothing\ne D\subseteq\{1,\ldots,8\}
 \text{ with }x(N_T(D))\le |D|-1.
\end{gathered}
\end{equation}
Thus admissibility includes failure of every target, in addition to the
anchor constraints. The cuts are alternatives within each target, but at
least one cut must hold for every target.

The cover can be reduced without further search. If $S'\subseteq S$ and
$b'\ge b$, then $x(S)\le b$ implies $x(S')\le b'$ for nonnegative $x$.
Together with coordinatewise inclusion of the root boxes, this identifies
49 cases contained in other cases, leaving 308. Write $u$ for the root upper
bounds. In 29 retained cases, $b+u(S^c)<15$ already contradicts the prescribed
total, so only 279 cases
need further exclusion proofs. The exact map and retained case numbers are
in \path{data/q5-root-reduction.json}; Lean checks all containments and
arithmetic exclusions. All 357 original root definitions remain available.

\begin{lemma}[Hall-budget projection]\label{lem:projection}
Suppose a root has anchor multiplicity $m$, budget $x(S)\le b$, and total
$N$, with the anchor outside $S$. For an integer $\lambda$ with
$0\le \lambda\le b$, put $G=N-b+\lambda$
and suppose $G\ge m$. Every admissible vector $x$ has a vector $y\le x$
with the same anchor multiplicity, total $G$, budget $y(S)\le \lambda$, and a
Hall deficiency for every target. It obeys the original upper bounds,
tightened to $\min(u_i,\lambda)$ on $S$.
\end{lemma}
\begin{proof}
First retain only $\min(x(S),\lambda)$ copies in $S$. This removes at most $b-\lambda$
copies and leaves the anchor untouched, so the remaining total is at least
$G$. Delete further non-anchor copies until the total is $G$; this is possible
because $G\ge m$. Every coordinate decreases, so all upper bounds and Hall
deficiency inequalities are preserved. Nonnegativity and $y(S)\le \lambda$ give
$y_i\le \lambda$ for $i\in S$.
\end{proof}

For our anchored covers, $b=7-m-|K|$, so
\[
 G=m+(N-7)+|K|+\lambda.
\]
At $N=15$, the reduced collection consists of the $m$ fixed anchor copies and
$8+|K|+\lambda$ other copies; in particular, $G\ge m$ is automatic. Apply the lemma
after selecting and normalising the original root, retaining its bounds.
No new anchor selection is required for the smaller collection.
The resulting 279 projected problems have totals between 9 and 15.
Their parameters and exceptional cases are recorded in
Appendix~\ref{app:verification}.

\section{Interval certificates}\label{sec:certificates}
For a projected problem, admissibility is defined by~\eqref{eq:admissible}
with tightened upper bounds and total $G$. In this section denote its
projected budget by $b$. We certify that no admissible vector exists.

Write a box as $\ell\le x\le u$. For a cut $x(S)\le r$, two necessary
conditions for feasibility in the box are
\begin{equation}\label{eq:possible}
  \ell(S)\le r,\qquad G\le r+u(S^c).
\end{equation}
The first follows from the lower bounds; the second follows from
$G=x(S)+x(S^c)$. When they hold, put
$\sigma=r-\ell(S)$ and $\gamma=r+u(S^c)-G$. Every satisfying vector obeys
\begin{equation}\label{eq:refine}
 x_i\le\min(u_i,\ell_i+\sigma)\quad(i\in S),\qquad
 x_i\ge\max(\ell_i,u_i-\gamma)\quad(i\notin S).
\end{equation}
For example, the upper bound follows by giving all other coordinates of $S$
their lower bounds; the lower bound follows by giving all other coordinates
of $S^c$ their upper bounds.

For a target, retain its cuts satisfying~\eqref{eq:possible}. If none remain,
no vector in the box can fail that target. Otherwise let $I$ and $U$ be the
intersection and union of their neighbourhoods, and let $\sigma_*,\gamma_*$ be the
largest corresponding $\sigma,\gamma$. Then all vectors in the box that fail this
target remain in the refined box
\begin{equation}\label{eq:summary}
 u'_i=\begin{cases}\min(u_i,\ell_i+\sigma_*)&i\in I,\\u_i&i\notin I,\end{cases}
 \qquad
 \ell'_i=\begin{cases}\max(\ell_i,u_i-\gamma_*)&i\notin U,\\\ell_i&i\in U.\end{cases}
\end{equation}
Indeed, a failing vector satisfies one of the retained cuts, and its bounds
in~\eqref{eq:refine} imply~\eqref{eq:summary}.

For a concrete example, use the archive's zero-based numbering for both
certificates and varieties. Projected certificate 28 starts with two copies of adjacent variety 3, total $G=14$ and budget zero.
All other lower bounds are zero, and the upper bounds sum to 40.
At this root, consider a refinement using target 4. Of that target's 255 cuts,
17 satisfy~\eqref{eq:possible}; their neighbourhood intersection is
$\{4,10,30\}$ and their maximum slack is $\sigma_*=1$.
The three corresponding upper bounds therefore decrease from 2 to 1.
Here varieties 3 and 4 have face tuples $(0,1,0,2,3,4)$ and
$(0,1,0,2,4,3)$; all indices refer to \texttt{data/five-colour-geometry.txt}.

The root budget is treated as
a family containing a single cut. The total $\sum_i x_i=G$ gives
\[
 \ell'_i=\max\!\left(\ell_i,G-\sum_{j\ne i}u_j\right),\qquad
 u'_i=\min\!\left(u_i,G-\sum_{j\ne i}\ell_j\right).
\]
A total-bound leaf closes exactly when $\sum_i\ell_i>G$ or
$\sum_i u_i<G$. A budget leaf closes when
$\ell(S)>b$ or $b+u(S^c)<G$; a target leaf closes when none of its
255 cuts satisfies~\eqref{eq:possible}. The checker thus has 77 closing
reasons: one total test, one budget test and 75 target tests. Refinements
must tighten at least one bound and leave
nonempty coordinate intervals; a split must satisfy $\ell_i\le v<u_i$.

A certificate is a finite tree of refinements and integer splits
$x_i\le v$ or $x_i\ge v+1$. Each leaf is excluded by total bounds or by a
cut family with no surviving cut. Induction on this tree proves that its
root contains no admissible vector. The separate C++ checker reads these
instructions and verifies the deductions; it performs no search and does
not use the search program's matching implementation.

\begin{proposition}[Certificate replay]\label{prop:replay}
The separate checker accepts an exclusion certificate for each of the
279 projected problems.
\end{proposition}
Archive sizes and rejection controls are recorded in
Appendix~\ref{app:verification}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:lower} gives $N_5\ge15$. A solution-free collection of fifteen
cubes would satisfy an exported root case by Proposition~\ref{prop:cover},
and would supply a Hall deficiency for every target. Containment and the initial
budget tests leave one of 279 roots. Lemma~\ref{lem:projection} supplies an
admissible vector in its projected problem, which Proposition~\ref{prop:replay}
and the sound interval deductions exclude. Hence $N_5\le15$.
\end{proof}

\section{Compatibility and missing-pair families}\label{sec:frames}
An edge type is the unordered pair of its incident face colours, with
repetition allowed. A source fits a noncorner edge position exactly when it
has an edge of the required type, since the incident faces can be aligned
by a proper rotation. A geometric edge parallel to a side of length $a$
contributes $a-2$ frame positions.

The frame arguments depend on how many positions a source can miss.
Lemmas~\ref{lem:cube-incidence} and~\ref{lem:transverse-corner} state the
shape-independent facts used in the directional bounds of
Section~\ref{sec:boxes}.
The following form of Hall's theorem isolates the matching step.

\begin{lemma}[Hall criterion with a matched subset]\label{lem:partial-matching}
Consider $L$ target positions and $N\ge L$ source copies. Suppose every
source misses at most $d$ positions. If a set $P_0$ of positions can be
matched to distinct copies, and every position outside $P_0$ has at least
$d$ neighbours, then all $L$ positions can be matched.
\end{lemma}
\begin{proof}
For a position set $D\subseteq P_0$, the given matching supplies $|D|$
neighbours. If $D\nsubseteq P_0$ and $|D|\le d$, a position in
$D\setminus P_0$ alone has at least $d$ neighbours. If $|D|>d$, every
source neighbours $D$, since none can miss all its positions. In each case
Hall's inequality holds.
\end{proof}

\emph{Universal-copy consequence.} In a pool of $N\ge L$ sources, if each
source misses at most $d$ of the $L$ positions and at least $d$ source copies
each fit all $L$ target positions, a complete matching exists. This is the case $P_0=\varnothing$
of Lemma~\ref{lem:partial-matching}.

\begin{lemma}[Missing pairs and shared corners]\label{lem:cube-incidence}
Every five-colour variety has eight distinct cyclic corner types.
An adjacent-repeat variety lacks exactly one bichromatic edge type;
an opposite-repeat variety lacks exactly two, which are disjoint.
Two disjoint missing pairs determine a unique opposite-repeat variety.
If either of two varieties is opposite-repeat, they share at least two
corner types. A target has at most one monochromatic edge; each bichromatic
type occurs on at most two edges, and a doubled type contains the repeated
colour. Thus two disjoint bichromatic types account for at most three
geometric target edges.
\end{lemma}
\begin{proof}
A missing bichromatic pair occupies opposite singleton faces: if a colour
is repeated, a face of the other colour cannot be opposite both copies.
An adjacent-repeat variety has one opposite pair of singleton faces, and an
opposite-repeat variety has two. Two disjoint missing pairs specify two
opposite face pairs, leaving the fifth colour on the remaining pair,
which determines a unique variety.

For the shared-corner assertion, let the opposite-repeat variety repeat
$r$, with singleton opposite pairs $\{\alpha,\beta\}$ and
$\{\gamma,\delta\}$. It contains both cyclic orientations of each
$rxy$ with $x\in\{\alpha,\beta\}$ and $y\in\{\gamma,\delta\}$.
In the other variety, an $r$-face with no adjacent $r$-face has at least
three distinct colours around it. Their cyclic order crosses between the
two pairs at least twice, giving two shared corners. If its $r$-faces
are adjacent, the other neighbours of each form a path of three distinct
colours. Each path crosses between the pairs and gives a shared corner,
and these have different types. Corner counts are symmetric: a five-colour
variety has eight distinct cyclic corner types, since the only repeated
colour multisets occur at the two ends of an edge, in opposite cyclic orders.

Only the repeated colour can form a monochromatic edge. Two singleton
faces meet along at most one edge; hence a doubled bichromatic type
contains the repeated colour and occurs at most twice. Two disjoint types
cannot both contain that colour, proving the final bound.
\end{proof}

\begin{lemma}[A transverse edge forces a common corner]\label{lem:transverse-corner}
Let source and target both be adjacent-repeat varieties. If the source
lacks the type of a target edge not parallel to the target's monochromatic
edge, then it shares a corner type with the target.
\end{lemma}
\begin{proof}
Relabel the colours and rotate the target to $T=(0,1,0,2,3,4)$.
Its monochromatic edge is parallel to $z$.
The types occurring on edges transverse to the monochromatic edge are
$03,04,13,14,23,24$.  The proper half-turn interchanging the $x$- and
$y$-directions and reversing $z$, followed by the colour relabelling
$1\leftrightarrow2$, $3\leftrightarrow4$, fixes $T$ and pairs these types
as $(03,04)$, $(13,24)$, and $(14,23)$.  Thus three cases suffice.
For each missing type the source has its two colours on opposite faces.
The other three colours occur around that axis in one of two cyclic
orientations.  The three adjacent-repeat choices in each orientation
share six tricoloured corners.  Reading those common corners gives:
\[
\begin{array}{c|c|c}
\text{Missing type}&\text{Shared corners in one orientation}
 &\text{Shared corners in the other orientation}\\\hline
03&024,041&123\\
13&032&041,142\\
14&013,123&024
\end{array}
\]
Every entry is nonempty, so the source and target share a corner.
\end{proof}

For a bichromatic pair $\alpha\beta$, let $\mathcal H_{\alpha\beta}$ be the family of
varieties lacking that edge type.  In every such cube, $\alpha$ and $\beta$ are
opposite singleton faces.  The four faces around this axis use the other
three colours, one of them twice.  There are nine varieties in
$\mathcal H_{\alpha\beta}$: three opposite-repeat varieties $O_r$, and six
adjacent-repeat varieties $A_r^+$ and $A_r^-$, where $r$ is the repeated
colour.  The signs distinguish the two cyclic orientations of the three
distinct ring colours.  All three $A_r^+$ varieties share the same six
tricoloured corner types; all three $A_r^-$ varieties share the reverse
six types.

\begin{lemma}[The missing-pair corner array]\label{lem:fixed-missing-pair}
The eight corners of an opposite-repeat target $O_r\in\mathcal H_{\alpha\beta}$
form a $2\times2$ array with two positions per cell. Rows correspond to
the two unordered ring-colour pairs involving $r$, and columns to their
cyclic orientations. A source $O_r$ fits every cell; the other two
opposite-repeat varieties each fit one row; and the positive and negative
adjacent-repeat varieties fit the corresponding columns.
Consequently, every variety in $\mathcal H_{\alpha\beta}$ shares at least four
corner types with every opposite-repeat variety in that family.
\end{lemma}
\begin{proof}
Each cell contains one corner at each end of the $\alpha\beta$ axis.
Reading the ring colours gives the stated incidences. Figure~\ref{fig:ring-array}
shows the example $O_2=(0,1,2,2,3,4)$ in $\mathcal H_{01}$, with $+$
chosen to include $023$. Relabelling the three ring colours gives the
other two targets, and relabelling the palette gives every missing-pair
family. Cyclic rotations identify corner labels. In particular, the
two positions in each cell have identical neighbourhoods among sources
in $\mathcal H_{\alpha\beta}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3cm,y=1.1cm]
\fill[blue!8] (0,0) rectangle (1,2);
\fill[orange!12] (1,0) rectangle (2,2);
\draw (0,0) rectangle (2,2);
\draw (1,0)--(1,2); \draw (0,1)--(2,1);
\node at (.5,1.5) {$023,132$};
\node at (1.5,1.5) {$032,123$};
\node at (.5,.5) {$042,124$};
\node at (1.5,.5) {$024,142$};
\node[align=center] at (.5,2.45) {$A_r^+$ sources\\positive column};
\node[align=center] at (1.5,2.45) {$A_r^-$ sources\\negative column};
\node[anchor=east,align=right] at (-.1,1.5) {pair $23$\\$O_3$ fits this row};
\node[anchor=east,align=right] at (-.1,.5) {pair $24$\\$O_4$ fits this row};
\node at (1,-.45) {$O_2$ fits all four cells};
\end{tikzpicture}
\caption{Corner array of $O_2$ in the family lacking $01$.
Each cell contains two target positions. Here $r\in\{2,3,4\}$;
all three adjacent-repeat sources of a given sign fit the same column.}
\label{fig:ring-array}
\end{figure}

\section{Rectangular boxes}\label{sec:boxes}
We prove Theorem~\ref{thm:all-boxes}. A prescribed-family corner lemma
and a uniform lower obstruction come first, followed by the thin-box
upper bounds and the remaining shapes. The only certified input is
Theorem~\ref{thm:main}; the prescribed-family lemma is independent of it.

After ordering the sides as $a\le b\le c$, the upper bound has three
exhaustive regimes:
\begin{center}
\begin{tabular}{ll}
\toprule
Shape & Main mechanism\\
\midrule
$a=2,\ b=3$ & Exceptional-defect control and retargeting\\
$a=b=2$ & Concentration and retargeting along a rod\\
$a+b\ge6$ & Weighted compatibility and reservations\\
\bottomrule
\end{tabular}
\end{center}
For the quantitative arguments, write
$m=a-2$, $t=b-2$, $M=c-2$, and $\tau=m+t+M$. Thus
$L=8+4\tau$ is the frame size, and $N$ is the number of available copies.
A source's \emph{defect} is the number of target positions it misses.
The parameter $d$ is the Hall cutoff; a bichromatic pair is called rare
when at most $d-1$ sources possess it. Its missing family then has at least
$N-d+1$ copies. The main bounds are:
\begin{center}
\small
\begin{tabular}{llll}
\toprule
Regime & $N=L$ & $d$ & Exceptional Hall sets\\
\midrule
$2\times3\times c$, $c\ge4$ & $12+4M$ & $2M+6$ & Size $d+1$; Theorem~\ref{thm:23c-sharp}\\
$2\times2\times c$, $c\ge5$ & $8+4M$ & $2M+4$ & Sizes $d+1,d+2$; Theorem~\ref{thm:sharp-rods-upper}\\
$a+b\ge6$ & $8+4\tau$ & $\tau+M+6$ & Reservations; Theorem~\ref{thm:boxes-wide}\\
\bottomrule
\end{tabular}
\end{center}
In the wide regime every source's defect is at most $d$. The last column
lists the exceptional Hall-set sizes that require additional arguments in
the thin regimes; these are distinct from individual source defects and are handled by
concentration and retargeting. The smaller boundary shapes are treated
separately, with spare sources where necessary.
We establish the thin regimes first, then the general weighted bound.
In each case an initial corner matching verifies part of Hall's inequalities;
the final matching may rearrange those placements.

\begin{lemma}[Rare pairs]\label{lem:rare-pairs}
In a collection of five-colour cubes, any family of bichromatic pairs each
missing from more than half the source copies consists of at most two
pairwise disjoint pairs.
\end{lemma}
\begin{proof}
The missing families of two such pairs intersect. A source missing both
pairs forces them to be disjoint, by Lemma~\ref{lem:cube-incidence}.
There are at most two disjoint pairs in a five-colour palette.
\end{proof}

\subsection{Corners from a missing-pair family}
Retain the family $\mathcal H_{\alpha\beta}$ from Lemma~\ref{lem:fixed-missing-pair},
with its opposite-repeat varieties and their $2\times2$ corner array.
Write $K(W)$ for the cyclic corner types of $W$.

\begin{lemma}[Corner projections onto a missing-pair family]\label{lem:thin-projections}
Fix a bichromatic pair $\alpha\beta$.  Let $C^+$ and $C^-$ be the two sets of six
tricoloured corner types shared by the three adjacent-repeat varieties of
the respective cyclic orientations in $\mathcal H_{\alpha\beta}$.  An
opposite-repeat variety in $\mathcal H_{\alpha\beta}$ has four corners in each set.
For a source $W\notin\mathcal H_{\alpha\beta}$, put
\[
 p(W)=|K(W)\cap C^+|,\qquad m(W)=|K(W)\cap C^-|.
\]
Then
\[
 (p(W),m(W))\in\{(4,0),(2,1),(1,2),(2,2),(0,4)\}.
\]
\end{lemma}

\begin{proof}
Relabel the poles as $0,1$ and the ring colours as $2,3,4$.  Choose the
positive orientation so that
\[
 C^+=\{023,034,042,124,132,143\},\qquad
 C^-=\{024,032,043,123,134,142\}.
\]
Triples denote cyclic classes; face order is $(+x,-x,+y,-y,+z,-z)$.  The following table gives representatives of
all geometric cases outside $\mathcal H_{01}$, up to a colour permutation
preserving the pole pair and a simultaneous reflection, which may exchange
$C^+$ and $C^-$.  Such a reflection is only a symmetry of this incidence
calculation, not an allowed assembly move.
\[
\begin{array}{c|cc}
 W&p(W)&m(W)\\\hline
 (0,0,1,2,3,4)&2&2\\
 (0,1,0,2,3,4)&0&4\\
 (0,2,0,3,1,4)&2&1\\
 (0,2,1,2,3,4)&0&4\\
 (0,2,1,3,2,4)&2&1\\
 (0,2,1,3,4,4)&2&2
\end{array}
\]
To see that these cases exhaust the possibilities, first suppose a pole
colour is repeated.  Its two faces are either opposite, or adjacent; in
the latter case the other pole is opposite one repeated face or adjacent
to both.  If a ring colour is repeated, the two pole faces must be
adjacent, since otherwise $W$ belongs to $\mathcal H_{01}$.  Fix them at
$x^+$ and $y^+$.  Among the remaining faces $x^-,y^-,z^+,z^-$, an opposite
repeated pair is $z^+,z^-$.  An adjacent repeated pair is either $x^-,y^-$,
or one of $x^-,y^-$ together with one of $z^+,z^-$.  These are the final
three rows.

Each entry follows by reading the eight corners of the displayed cube.
The projections of the nine family
varieties themselves are $(6,0),(0,6)$, and $(4,4)$, as follows directly
from their ring descriptions.
\end{proof}

\begin{lemma}[Eight cubes with a common missing pair]\label{lem:eight-common-missing}
Eight cubes from $\mathcal H_{\alpha\beta}$, together with any three additional
five-colour cubes, have a corner solution whose target belongs to
$\mathcal H_{\alpha\beta}$.
\end{lemma}

\begin{proof}
Let $O,P,Q$ count the opposite-repeat, positive
adjacent-repeat, and negative adjacent-repeat copies among the chosen eight.
Thus $O+P+Q=8$; $C^+$ and $C^-$ are as in Lemma~\ref{lem:thin-projections}.

If $O+\min(P,Q)\ge4$, the $2\times2$ Hall argument gives an
opposite-repeat corner solution from these eight copies alone. Explicitly,
choose $O_r$ whose opposite-repeat multiplicity is maximal. Each other
opposite-repeat multiplicity is at most $O/2$: it is no larger than the
chosen multiplicity, and their sum is at most $O$. Among these eight family
sources, the two positions in a cell have identical neighbourhoods. Any
deficient set can therefore be enlarged to a union of whole cells without
enlarging its neighbourhood. Each cell has
at least $O/2+\min(P,Q)\ge2$ neighbours, each row has at least
$8-O/2\ge4$, and each column has at least $O+\min(P,Q)\ge4$.
Every other nonempty union of cells has all eight copies as neighbours.

Otherwise exchange the signs so that $O+Q\le3$. Put
$\kappa=O+Q=8-P$, so $P\ge5$ and $0\le \kappa\le3$.
Some positive variety $A_r^+$ occurs at least twice. If its eight
corners have a matching among all eleven copies, we are done. Otherwise,
choose a deficient Hall set $D$ of its corners. The two copies of
$A_r^+$ fit every corner, so $|D|\ge3$ and $D$ contains a tricoloured
corner. All $P$ positive copies are therefore neighbours of $D$.
Let $R$ be its other neighbours and put $U=C^+\setminus D$, $u=|U|$.
Since $|D|+u\le8$,
\[
 P+|R|<|D|\le8-u,\qquad |R|+u\le \kappa-1.
\]
Remove the $P$ positive copies and the copies in $R$. Every surviving
copy has all its positive corners in $U$, and $u\le2$.

Every family opposite-repeat variety has four corners in $C^+$, so no
such chosen copy remains. At least
\[
 \kappa-|R|\ge u+1
\]
of the chosen nonpositive copies remain, and all of them are negative
adjacent-repeat copies. Each fits every corner in $C^-$. The remaining
pool has at least
\[
 \kappa+3-|R|\ge4+u
\]
copies.

Lemma~\ref{lem:thin-projections} gives the following implications for every source:
\[
\begin{array}{c|ccc}
 |K(W)\cap C^+|\le u &u=0&u=1&u=2\\\hline
 |K(W)\cap C^-|\ge&4&2&1.
\end{array}
\]
Indeed, the family varieties have projection sizes $(6,0),(0,6),(4,4)$,
and every variety outside the family has one of
$(4,0),(2,1),(1,2),(2,2),(0,4)$.

Partition $C^-$ into three pairs, indexed by the unordered pairs of ring
colours. The negative half of each family opposite-repeat target is the
union of two of these pairs. We will match one such four-position half
using the remaining pool, then use four positive copies for its positive
half.

Let $j$ be the number of negative-family copies in the remaining pool;
thus $j\ge u+1$. If $j\ge4$, the conclusion is immediate. If $j=3$,
another remaining copy fits at least one negative corner; choose a target
whose negative half contains it and fill the other three positions with
negative-family copies.

If $j=2$, then $u\le1$. Two other remaining copies each fit at least two
negative corners, so they can be assigned distinct ones. Any two negative
corners lie in the union of two of the three pairs. Choose the corresponding
opposite-repeat target and fill its other two negative positions with the
two negative-family copies.

Finally, if $j=1$, then $u=0$, and there are at least three other copies,
each fitting at least four of the six negative corners. Choose one of
these copies $W$. Some union of two of the three pairs contains at least
three of its negative corners. In that four-position half, every other
copy fits at least two positions. Hence $W$ and any two other copies can
be matched to three distinct positions: two copies have at least two
neighbours, and all three together have at least three. The one
negative-family copy fills the fourth position.

In every case we obtain the negative half of an opposite-repeat target
in $\mathcal H_{\alpha\beta}$. Four of the $P\ge5$ positive copies fill its
positive half. The positive copies used here are disjoint from the surviving pool. This proves the lemma.
\end{proof}

\subsection{A uniform lower bound}

\begin{samepage}
\begin{lemma}[A three-variety obstruction]\label{lem:thin-three-variety-obstruction}
Let $a,b,c\ge2$ and put $\tau=a+b+c-6$. In face order
$(+x,-x,+y,-y,+z,-z)$, define
\[
 U=(0,1,0,2,3,4),\qquad
 V=(0,1,1,2,3,4),\qquad
 W=(0,3,1,4,2,3).
\]
The collection
\[
 U+(\tau+5)V+(\tau+6)W
\]
of $2\tau+12$ cubes has no $a\times b\times c$ frame using all five
colours. In particular, $U+7V+8W$ fails for both a $2\times3\times3$
frame and a $2\times2\times4$ box.
\end{lemma}
\end{samepage}

\begin{proof}
The corner types are
\[
\begin{array}{c|l}
 U&003,004,013,024,032,041,123,142\\
 V&113,114,013,024,032,041,123,142\\
 W&133,334,012,024,031,043,132,234.
\end{array}
\]
Triples denote cyclic classes. The only two-colour types in their union
are $003,004$, $113,114$, and $133,334$. An adjacent-repeat target must
therefore repeat colour $0$, $1$, or $3$. Its two repeated-colour corners
force the colours on the opposite faces at the ends of its monochromatic
edge to be, respectively, $\{3,4\}$, $\{3,4\}$, or $\{1,4\}$.
The two orders of the remaining colours give $U,V,W$, respectively, and
their mirrors. The mirrors of $U$ and $V$ require $023$, which is absent
from the union; the mirror of $W$ requires $021$, also absent.

An opposite-repeat target requires both cyclic orientations of four
distinct unordered tricoloured triples. The union above contains both
orientations only for $013$ and $123$. Thus no opposite-repeat target
is possible. The only corner-supported targets are $U,V,W$.

The corners $003$ and $004$ of target $U$ each require a $U$ copy, but only
one is available.

For target $V$, seven of its corner types are absent from $W$; the only
shared type is $024$. In addition, exactly one geometric edge in each
coordinate direction has a type absent from $W$: these are $14,14,11$.
Consequently, in any orientation of an $a\times b\times c$ frame,
$7+\tau$ positions require a $U$ or $V$ source. There are only $\tau+6$
such copies.

For target $W$, seven corner types are absent from both $U$ and $V$.
Again, one geometric edge in each direction has a private type, now
$34,33,34$. Hence $7+\tau$ positions require a $W$ source, whereas only
$\tau+6$ are available.

Every possible target therefore fails
(Figure~\ref{fig:uniform-obstruction}).
\end{proof}

\begin{figure}[ht]
\centering
\input{uniform-obstruction}
\caption{The uniform obstruction $U+(\tau+5)V+(\tau+6)W$, where $\tau=a+b+c-6$.
Each net has $+x$ at its centre, and corner types are read
counterclockwise from outside. Only $U$, $V$ and $W$ can be targets.
Their pools are $U$ alone, $U$ or $V$, and $W$ alone; faded corner types
also occur on a cube outside the pool. For $V$ and $W$, one edge in each
direction has a private type, and these edges have $\tau$ noncorner positions
in total.}
\label{fig:uniform-obstruction}
\end{figure}

\begin{proposition}\label{cor:all-lower-bounds}
For every $a,b,c\ge2$,
\[
 F_5(a,b,c)\ge\max\{15,\;4(a+b+c)-16,\;2(a+b+c)+1\}.
\]
\end{proposition}
\begin{proof}
The three terms follow from the fourteen-cube corner obstruction (Lemma~\ref{lem:lower}),
the number of frame positions, and
Lemma~\ref{lem:thin-three-variety-obstruction}, respectively.
\end{proof}

\subsection{Choosing a thin target}

\begin{lemma}[Choosing a target when one side has length two]\label{lem:thin-target}
Let $2\le b\le c$ and suppose $N\ge15$ five-colour sources are available.
There is a corner-solvable target and an orientation for a $2\times b\times c$
frame in which every noncorner edge position has a bichromatic requirement
possessed by at least $\lceil N/2\rceil$ sources. An adjacent-repeat target's
monochromatic edge is parallel to a side of length two. If $b=2$ and the
target is opposite-repeat, its repeated-colour axis can also be placed along $c$.
\end{lemma}
\begin{proof}
Put $h=\lceil N/2\rceil$ and call a bichromatic pair rare if fewer than $h$
sources possess it. Its missing family has at least
$N-h+1=\lfloor N/2\rfloor+1>N/2$ members, hence at least eight.
The missing families of any two rare pairs intersect, so
Lemma~\ref{lem:rare-pairs} gives at most two rare pairs, which are disjoint.

If no pair is rare, the fifteen-cube theorem supplies a corner target.
Put its monochromatic edge, if any, parallel to a side of length two,
where it contributes no noncorner positions. All actual edge requirements
are then bichromatic and have at least $h$ neighbours. For an opposite
rod target, put the repeated-colour axis along $c$.

Otherwise choose a rare pair $\alpha\beta$. Apply
Lemma~\ref{lem:eight-common-missing} to eight sources from
$\mathcal H_{\alpha\beta}$ and any three others. The resulting corner
solution has a target in that family. Put its singleton $\alpha\beta$
axis along a side of length two. Every actual edge requirement joins a
pole colour to a ring colour, so it avoids $\alpha\beta$ and the other
possible rare pair, whose colours are both ring colours. The possible
monochromatic edge is parallel to the short axis. In an opposite rod
target the repeated-colour axis is perpendicular to the singleton axis,
so it can simultaneously be put along $c$.
\end{proof}

\subsection{The smallest thin box}

\begin{lemma}[Compatibility for a thin frame]\label{lem:thin-compatibility}
Choose an orientation of a five-colour target for a $2\times2\times3$
frame such that its four noncorner edge positions are bichromatic.
Every source cube fits at least four of the twelve positions.
\end{lemma}

\begin{proof}
If either source or target is opposite-repeat,
Lemma~\ref{lem:cube-incidence} gives two shared corners.
The four parallel bichromatic edges have either four distinct types or
two types occurring twice each. In the latter case both contain the
target's repeated colour. The source's missing pairs are disjoint, so
it fits at least two of these edges, giving four compatible positions.

If both varieties are adjacent-repeat, the four parallel edge types are
distinct and transverse to the monochromatic edge. The source fits either
all four, or at least three and a corner by
Lemma~\ref{lem:transverse-corner}. Again it fits four positions.
\end{proof}

\begin{theorem}[The $2\times2\times3$ box]\label{thm:223}
We have
\[
 F_5(2,2,3)=15.
\]
In particular, any fifteen five-colour cubes contain twelve that form a
$2\times2\times3$ box with monochromatic exterior faces using all five
colours.
\end{theorem}

\begin{proof}
The fourteen-cube corner obstruction (Lemma~\ref{lem:lower}) gives the lower bound: the eight
corner cubes of any box would themselves give a corner solution.

For the upper bound, apply Lemma~\ref{lem:thin-target} to fifteen sources.
The target has a corner matching, and each of its four noncorner edge
positions has a bichromatic requirement with at least eight neighbours.

For this target and orientation, every source fits at least
four of the twelve positions, by Lemma~\ref{lem:thin-compatibility}.
Thus each source misses at most eight positions.

Apply Lemma~\ref{lem:partial-matching} with the corners as $P_0$,
$L=12$, $N=15$ and $d=8$. It supplies a matching of all twelve positions
to distinct source copies. The final matching may rearrange the preliminary
corner placements.
\end{proof}

\subsection[Sharp thresholds for 2 by 3 by c frames]{Sharp thresholds for $2\times3\times c$ frames}

\begin{lemma}[Compatibility for $2\times3\times c$]\label{lem:23c-compatibility}
Let $M=c-2\ge2$ and put $d=2M+6$. Orient a five-colour target for
a $2\times3\times c$ frame so that its monochromatic edge, if any,
is parallel to the side of length two. An adjacent-repeat source misses
at most $d$ positions, and an opposite-repeat source misses at most
$d+1$ positions. If a source misses $d+1$ positions, it is the unique
opposite-repeat variety lacking the two bichromatic types appearing
among those missed edge positions.
\end{lemma}

\begin{proof}
The nonzero edge weights, counting noncorner positions, are $1,M$.
By Lemma~\ref{lem:cube-incidence},
for an opposite-repeat source,
at most six corners are incompatible. Its two missing bichromatic pairs
are disjoint, so at most three geometric edges are incompatible, with
at most two parallel to either nonzero direction. If their counts are
$k_1,k_M$, the defect is at most
\[
 6+k_1+Mk_M\le6+3+2(M-1)=2M+7=d+1.
\]
Equality requires six incompatible corners, two incompatible long
edges, and one incompatible edge of weight $1$. These three geometric
edges display exactly two bichromatic types: there are at least two
because any target type occurs at most twice, and at most two because
the source lacks only two types. They are disjoint and determine the
opposite-repeat source variety uniquely.

An adjacent-repeat source lacks only one bichromatic type. Against an
opposite-repeat target, at most six corners and edge positions of total
weight $2M$ are incompatible, giving defect at most $d$.
Against an adjacent-repeat target, an incompatible edge lies transverse
to the monochromatic edge, so Lemma~\ref{lem:transverse-corner}
gives a shared corner.
The absent type contributes weight at most $M+1$: a doubled type has
one edge in each nonzero direction. The defect is therefore at most
\[
 7+(M+1)=M+8\le2M+6=d.
\]
If no actual edge is incompatible, the defect is at most eight, which
is also at most $d$.
\end{proof}

\begin{lemma}[An opposite-repeat target along the short axis]
\label{lem:23c-opposite-short}
Let $c\ge3$. For a $2\times3\times c$ frame, orient an opposite-repeat target with
its repeated-colour axis along the side of length two. Every source
misses at most $2(c-2)+6$ positions.
\end{lemma}

\begin{proof}
Every actual edge type contains the target's repeated colour. By
Lemma~\ref{lem:cube-incidence}, a source
can lack at most one such bichromatic type, because its missing pairs
are disjoint. The absent type accounts for at most two parallel geometric
edges, of total weight at most $2(c-2)$. At least two corners are shared,
so at most six further positions are missed.
\end{proof}

\begin{theorem}[The remaining $2\times3\times c$ frames]
\label{thm:23c-sharp}
\[
 F_5(2,3,3)=17,\qquad
 F_5(2,3,c)=4c+4\quad(c\ge4).
\]
\end{theorem}

\begin{proof}
First let $c=3$ and take seventeen sources. Lemma~\ref{lem:thin-target}
gives a corner target with its possible monochromatic edge along the side
of length two and at least nine neighbours for each actual edge position.

Every source misses at most nine of the sixteen frame positions. Indeed,
if source or target is opposite-repeat, at most six corners and three
actual geometric edges are incompatible. If both are adjacent-repeat,
at most two actual geometric edges are incompatible; whenever one is
incompatible, Lemma~\ref{lem:transverse-corner} supplies a shared corner. If no edge
is incompatible, at most eight positions are missed.

The chosen target has a corner matching, and every edge requirement has
at least nine neighbours. Lemma~\ref{lem:partial-matching}, with the corners
as the matched subset, completes the frame. This proves $F_5(2,3,3)\le17$; the
collection $U+7V+8W$ in Lemma~\ref{lem:thin-three-variety-obstruction}
gives equality.

Now let $c\ge4$, put $M=c-2\ge2$, and set
\[
 d=2M+6,\qquad N=4M+12=2d.
\]
There are $N=4c+4$ frame positions. Apply Lemma~\ref{lem:thin-target} to
any $N$ sources. The target has a corner matching, its possible monochromatic
edge lies along the side of length two, and every actual edge requirement
has at least $d=N/2$ neighbours. Hall's inequality
holds for corner-only sets, and for any set of at most $d$ positions
containing an edge. By Lemma~\ref{lem:23c-compatibility}, sets of more
than $d+1$ positions neighbour every source.

Suppose the frame has no matching. A deficient Hall set $D$ must therefore
have exactly $d+1$ positions. Every nonneighbour misses all of those
positions, so Lemma~\ref{lem:23c-compatibility} says that all nonneighbours
have one opposite-repeat variety $V$, determined by the two absent
bichromatic types. Since $D$ has at most $d$ neighbours among $N=2d$
copies, the inventory contains at least $d$ copies of $V$.

Retarget the frame to $V$ with its repeated-colour axis along the side
of length two. By Lemma~\ref{lem:23c-opposite-short}, every source misses
at most $d$ positions. The $d$ copies of $V$ fit every position, so the universal-copy consequence
of Lemma~\ref{lem:partial-matching} supplies a frame.

Thus $N$ sources always suffice. The number of frame positions supplies
the matching lower bound.
\end{proof}

\subsection[Sharp thresholds for 2 by 2 by c boxes]{Sharp thresholds for $2\times2\times c$ boxes}

Put $M=c-2$. The frame of a $2\times2\times c$ box consists of eight
corners and four parallel geometric edges, each with $M$ positions. Its
size is $L=4M+8=4c$. We call an orientation of an adjacent-repeat target
\emph{transverse} if its monochromatic edge is not parallel to the long
axis. For an opposite-repeat target, its \emph{axial} orientation has
its repeated-colour axis along the long direction.

\begin{lemma}[Directional compatibility]\label{lem:rod-compatibility}
Let $M\ge2$.
\begin{enumerate}
\item For a transverse adjacent-repeat target, every adjacent-repeat
source misses at most $M+7$ positions. Every opposite-repeat source
misses at most $2M+6$ positions. An opposite-repeat source missing more
than $M+6$ positions must be one of two varieties; their missing
long-edge types are complementary pairs.
\item For an axial opposite-repeat target $V$, every source misses at
most $d=2M+4=L/2$ positions. If $M\ge3$, a source different from $V$
can miss $d$ positions only if it is one of the other two opposite-repeat
varieties with the same repeated colour. These two varieties have
complementary missing long-edge types.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), write the target in face order $(+x,-x,+y,-y,+z,-z)$ as
\[
 (r,\alpha,r,\beta,\gamma,\delta),
\]
and take the long direction to be $x$. Its four long-edge types are
\[
 r\gamma,\quad r\delta,\quad \beta\gamma,\quad \beta\delta.
\]
An adjacent-repeat source lacks at most one of these. If it lacks one,
Lemma~\ref{lem:transverse-corner} gives a shared corner, so its defect
is at most $M+7$. If it lacks none, its defect is at most eight, also
bounded by $M+7$.

By Lemma~\ref{lem:cube-incidence}, an opposite-repeat source shares at
least two corners and lacks at most
two long-edge types, giving defect at most $2M+6$. To lack two of the
four displayed types, its two missing pairs must be one of the disjoint
matchings
\[
 \{r\gamma,\beta\delta\}\qquad\text{or}\qquad\{r\delta,\beta\gamma\}.
\]
Each matching determines exactly one opposite-repeat variety, with
repeated colour $\alpha$. The two varieties have complementary missing
long-edge types. Every other opposite-repeat source lacks at most one
long-edge type, and hence has defect at most $M+6$.

For (ii), let the repeated colour of $V$ be $r$, and put its singleton
opposite pairs on the two transverse axes. The four long-edge types are
the four edges of the resulting $K_{2,2}$ on the singleton colours.
The other two opposite-repeat varieties with repeated colour $r$ each
share four corners and two long-edge types with $V$. Their compatible
position count is $4+2M=d$, and their missing long-edge pairs are
complementary.

Every adjacent-repeat source lacks at most one long-edge type. An
opposite-repeat source with repeated colour different from $r$ also
lacks at most one: one of its two missing pairs contains $r$, whereas
no long-edge type does. By Lemma~\ref{lem:cube-incidence}, these sources share at least two
corners with $V$, so they fit at least $2+3M\ge d$ positions. If $M\ge3$, this last
inequality is strict. The target variety $V$ itself fits every position.
This proves both assertions.
\end{proof}

\begin{lemma}[Concentrated opposite-repeat copies]\label{lem:rod-concentration}
Let $M\ge3$ and $d=2M+4$. A collection of $2d=4M+8$ cubes containing
at least $d-1$ copies of one opposite-repeat variety forms a
$2\times2\times(M+2)$ box.
\end{lemma}

\begin{proof}
Let that variety be $V$ with multiplicity $v$. Use its axial target
orientation. Every source misses at most $d$ positions. If $v\ge d$, the universal-copy consequence of
Lemma~\ref{lem:partial-matching} applies, since $N=L=2d$.

Suppose $v=d-1$. The same reasoning handles all position sets except
sets $D$ of size exactly $d$. If such a set fails Hall, no non-$V$
copy neighbours it. Those copies must each miss $d$ positions, so
Lemma~\ref{lem:rod-compatibility}(ii) restricts them to the other two
opposite-repeat varieties with the same repeated colour. Since $d>8$,
$D$ contains a long-edge position. The two candidate varieties have
complementary missing long-edge types, so at most one can be absent
from the neighbourhood of $D$. All $2d-v=d+1$ non-$V$ copies are
therefore one variety $W$. Using $W$ as the axial target gives the
previous case, with at least $d$ universal copies, and completes the box.
\end{proof}

\begin{theorem}[Thin rods]\label{thm:sharp-rods-upper}
\[
 F_5(2,2,4)\le17,
 \qquad
 F_5(2,2,c)=4c\quad(c\ge5).
\]
\end{theorem}

\begin{proof}
First let $c=4$, so $M=2$ and $L=16$, and take seventeen source
copies. Lemma~\ref{lem:thin-target} gives a corner target, transverse if
adjacent-repeat and axial if opposite-repeat, with at least nine sources
for every long-edge type.
If the target is opposite-repeat, every source misses at most eight positions
by Lemma~\ref{lem:rod-compatibility}. Lemma~\ref{lem:partial-matching},
with the corners as the matched subset, completes the frame.

For an adjacent-repeat target, adjacent-repeat sources miss at most nine
positions and opposite-repeat sources at most ten. A failing Hall set
$D$ cannot consist only of corners. Since it contains an edge position,
it has at least nine neighbours; and if $|D|>10$, it neighbours every
source. Therefore a failure would have $|D|=10$ and exactly nine
neighbours. Its eight non-neighbouring source copies must all be
opposite-repeat. Each must miss two long-edge types, since otherwise
its defect is at most $M+6=8$. The two candidate varieties in
Lemma~\ref{lem:rod-compatibility}(i) have complementary missing
long-edge types. As $D$ contains an edge position, all eight copies
must be the same opposite-repeat variety $V$.

For the axial target $V$, every source misses at most eight positions.
Its eight universal copies and $N=17\ge L=16$ satisfy the universal-copy
consequence of Lemma~\ref{lem:partial-matching}, proving the upper bound.

Now let $M=c-2\ge3$, put $d=2M+4$, and take exactly $N=2d=L$
cubes. Lemma~\ref{lem:thin-target} gives a transverse or axial corner
target as appropriate, with at least $d=N/2$ sources for each long-edge type. An opposite-repeat
target is completed directly by Hall, since every source misses at
most $d$ positions.

For an adjacent-repeat target, adjacent-repeat sources miss at most
$M+7\le d$ positions; opposite-repeat sources miss at most
$2M+6=d+2$. Any failing Hall set $D$ therefore has
\[
 d+1\le |D|\le d+2.
\]
It has at most $d+1$ neighbours, leaving at least $d-1$ non-neighbouring
source copies. All are opposite-repeat. An opposite-repeat source
missing only one long-edge type has defect at most $M+6<d+1$, so
all these copies are among the two varieties in
Lemma~\ref{lem:rod-compatibility}(i). Since $D$ contains an edge,
all must be one variety $V$. Lemma~\ref{lem:rod-concentration} then
supplies a box from the original collection. Thus every collection of
$L=4c$ cubes works. The number of positions gives the matching lower
bound.
\end{proof}

\begin{proposition}[Complete rod threshold]\label{cor:sharp-rods}
Together with Theorem~\ref{thm:main}, Theorem~\ref{thm:223} and
the sixteen-cube obstruction of Lemma~\ref{lem:thin-three-variety-obstruction},
Theorem~\ref{thm:sharp-rods-upper} gives
\[
 F_5(2,2,c)=\max\{15,\,4c,\,2c+9\}\qquad(c\ge2).
\]
Equivalently, the values are $15,15,17$ for $c=2,3,4$, respectively,
and $4c$ for every $c\ge5$.
\end{proposition}
\begin{proof}
The cases $c=2,3$ are the established corner and smallest thin-box
thresholds. For $c=4$, Lemma~\ref{lem:thin-three-variety-obstruction} and the seventeen-cube
upper bound give equality. For $c\ge5$, the number of positions gives
$F_5(2,2,c)=4c$, as proved above.
\end{proof}
\subsection{Boxes whose two shortest sides sum to at least six}

Order the side lengths as $2\le a\le b\le c$ and put
\[
 m=a-2,\qquad t=b-2,\qquad M=c-2,\qquad \tau=m+t+M.
\]
The frame has $L=8+4\tau$ positions. In this section assume $m+t\ge2$.

\begin{lemma}[Weighted compatibility]\label{lem:box-weighted}
Let $2\le a\le b\le c$ with $a+b\ge6$, so that $m+t\ge2$ and $M\ge1$.
Every source misses at most $d=\tau+M+6$ positions of every target frame.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cube-incidence}, if the target is opposite-repeat,
at most three geometric edges are
incompatible, with at most two in any direction. Their total weight is
at most $2M+t\le \tau+M$. At most six corners are incompatible, so the
claimed bound follows.

For an opposite-repeat source, take the adjacent-repeat target
\[
 (r,\alpha,r,\beta,\gamma,\delta),
\]
whose monochromatic edge is parallel to $z$.
A doubled bichromatic type, $r\gamma$ or $r\delta$, occupies one edge in each of
the $x,y$ directions. If such a type is missing, it and the monochromatic
edge contribute one edge in each direction; the other disjoint missing
type contributes at most one further edge. The missed weight is at most
$\tau+M$. If neither missing type is doubled, two missing single types
cannot have the same direction: the single types in each direction
share a colour. Adding the monochromatic edge therefore gives at most
three edges, with at most two parallel, again of weight at most
$2M+t\le \tau+M$. There are at most six incompatible corners.

For two adjacent-repeat varieties, at most three geometric edges are
incompatible. If there are at most two, the total defect is at most
\[
 2M+8\le \tau+M+6,
\]
because $m+t\ge2$. If there are three, they are the monochromatic edge
and a doubled missing bichromatic type, one edge in each direction.
Lemma~\ref{lem:transverse-corner}
gives a shared corner. The defect is at most
$\tau+7\le \tau+M+6$, since $M\ge1$.
\end{proof}

\begin{theorem}\label{thm:boxes-wide}
If $2\le a\le b\le c$ and $a+b\ge6$, then
\[
 F_5(a,b,c)=4(a+b+c)-16.
\]
\end{theorem}
\begin{proof}
Take $N=L=8+4\tau$ source copies and put $d=\tau+M+6$. Call a bichromatic
pair rare if at most $d-1$ copies possess it. Its missing family has
at least
\[
 N-d+1=3\tau-M+3
\]
copies, exceeding $N/2$ by $m+t-1\ge1$. Lemma~\ref{lem:rare-pairs}
again gives at most two disjoint rare pairs.

By Lemma~\ref{lem:partial-matching}, a target avoiding all rare pairs
has a full frame matching whenever its corners and monochromatic edge
positions have a matching: every other position has at least $d$
neighbours, and Lemma~\ref{lem:box-weighted} bounds each source's defect
by $d$.

\emph{No rare pair.} For each colour reserve up to $m$ sources having
that colour on adjacent faces, taking all such sources if fewer exist.
The reservations are disjoint. At least $N-5m\ge7m+8\ge15$ sources
remain when $m\ge1$; when $m=0$, none are reserved and $N\ge24$.
The corner theorem supplies a target on the unreserved sources.
Orient its possible monochromatic edge along the shortest direction.
If the target repeats colour $r$ adjacently, a compatible source with
adjacent $r$-faces survived the reservation, so the $r$-reserve has its
full size $m$. It fills the monochromatic edge. The Hall observation
completes the frame.

\emph{One rare pair $\alpha\beta$.} For each of the three ring colours,
reserve up to $m$ sources in the whole collection having that colour
on adjacent faces, again taking all such sources if fewer exist.
At most $3m$ family copies are removed, so $\mathcal H_{\alpha\beta}$ retains at least
\[
 (3\tau-M+3)-3m=3t+2M+3\ge8
\]
copies, and at least eleven total sources remain unreserved. Apply
Lemma~\ref{lem:eight-common-missing} to eight unreserved family copies
and any three further unreserved sources. The resulting corner target
lies in $\mathcal H_{\alpha\beta}$. Orient its $\alpha\beta$ axis along the shortest
direction. Any monochromatic edge is parallel to this axis and has its
full reserve of $m$ copies, by the same survivor argument. The target
avoids the only rare pair, so the Hall observation applies.

\emph{Two rare pairs $e,f$.} Their common missing variety $V$ is the
unique opposite-repeat variety with $e,f$ as singleton opposite pairs.
Its multiplicity satisfies
\[
 v\ge N-2(d-1)=2(m+t)-2\ge2.
\]
If $v\ge8$, use eight copies for the corners of $V$. If $4\le v\le7$,
the family $\mathcal H_e$ has at least eleven copies and hence at least
four not of variety $V$. Each shares at least four corners with $V$,
by the ring array. Place four such copies at distinct corners and fill
the other four with $V$. In either case, $V$ has no monochromatic edge
and avoids both rare pairs; the Hall observation applies.

\emph{The final exceptional case: $v=2$ or $3$.} Since
$v\ge2(m+t)-2$ and $v\le3$, we have $m+t=2$, hence $N=2d$.
The ordering $m\le t$ also gives $m\le1$. If $n_e,n_f$
count the sources possessing the rare pairs, then
\[
 n_e,n_f\le d-1,\qquad
 v\ge N-n_e-n_f.
\]
Consequently,
\[
 n_e,n_f\ge d-2,\qquad n_f+v\ge d+1.
\]
For each ring colour relative to $e$, reserve up to $m$ sources repeating
that colour adjacently, taking all if fewer exist. As in the one-rare-pair
case, at least eight $\mathcal H_e$-sources and eleven sources in total
remain unreserved. Apply Lemma~\ref{lem:eight-common-missing} to eight
unreserved family sources and three other unreserved sources. Orient the
resulting target $T\in\mathcal H_e$ with its $e$ axis shortest. Its corners
have a matching on the unreserved sources, and any monochromatic edge has
its full reserve of $m$ copies by the same survivor argument.

Within this family, $V$ shares at least four target corners and can
miss at most two geometric edges, both parallel to the $e$ axis. For
a different opposite-repeat target these are its two $f$-edges; for
an adjacent-repeat target they are its $f$-edge and monochromatic edge.
Thus $V$ misses at most $2m+4\le6$ actual positions.

The only Hall sets not covered as before contain bichromatic edge
positions of type $f$ and no non-rare bichromatic edge. Such a set $D$
has at least $n_f$ neighbours. If $|D|>n_f\ge d-2\ge8$, every copy
of $V$ is also a neighbour, since it misses at most six positions.
These are distinct from the $n_f$ copies possessing $f$, so
\[
 |\Gamma(D)|\ge n_f+v\ge d+1.
\]
This handles $|D|\le d$; larger sets neighbour every source. Hall's
theorem completes the frame in the final case.

The number of frame positions gives the lower bound, proving equality.
All preliminary placements certify Hall inequalities; the final
matching may rearrange them.
\end{proof}

\subsection{Completion of the classification}
\begin{proof}[Proof of Theorem~\ref{thm:all-boxes}]
Order the sides as $2\le a\le b\le c$. When $a+b\ge6$,
Theorem~\ref{thm:boxes-wide} gives $F_5=L$. The remaining possibilities
are exactly $(a,b)=(2,2)$ and $(2,3)$, settled by
Proposition~\ref{cor:sharp-rods} and Theorem~\ref{thm:23c-sharp}.
Together with the corner theorem at $(2,2,2)$, these give $F_5=15$
for sums six and seven, $F_5=17$ for sum eight, and $F_5=L$
for every larger sum. Proposition~\ref{cor:all-lower-bounds} proves
sharpness and yields the stated maximum formula.

For the complete box, take $\max\{abc,F_5(a,b,c)\}$ sources and first
choose a frame. Every source has every colour, so any unused source can
fill any face-interior position after a suitable proper rotation. All
fully interior positions are unrestricted. There are enough unused
sources to fill the remaining $abc-L$ positions. Conversely, any complete
box supplies a frame and uses $abc$ sources. Hence
\[
 G_5(a,b,c)=\max\{abc,F_5(a,b,c)\}.
\]
Putting $x=a-2$, $y=b-2$, and $z=c-2$ gives
\[
 abc-L=xyz+2(xy+xz+yz)\ge0,
\]
which simplifies this identity to the claimed formula for $G_5$.

If $(a,b)=(2,2)$, this formula is $\max\{4c,15,2c+9\}$: it exceeds
the volume only for $c=2,3,4$. In every other sorted case, $b\ge3$;
then $abc\ge18\ge15$ and
\[
 abc-2(a+b+c)-1\ge 2bc-2b-2c-5\ge1.
\]
The first inequality follows by increasing $a$ from two, and the second
is minimised at $b=c=3$. There are no further exceptions.
\end{proof}

\section{Constructing an assembly}\label{sec:construction}
The threshold theorem guarantees some target colouring, which need not be
specified in advance. It can be found by a bounded number of capacitated
matching problems, even when the side lengths are large.
Berkove, Eickemeyer and Schulman~\cite[Section 7]{BES} formulate frame
assembly as bipartite matching between individual cubes and positions.
Here we compress equal source varieties and geometric requirements into
a network of constant size.

\begin{proposition}[Compressed construction]\label{prop:construction}
Given an explicit list of $q$ sources and $a,b,c\ge2$, one can find a
frame or a complete-box assembly, or report that none exists, in $O(q)$ time.
This bound holds for every explicit input, including unsuccessful ones.
It uses the word-RAM model with the input sizes, dimensions and output
indices fitting in a word. Write $L=4(a+b+c)-16$ for the frame size.
For sources given as 75 binary multiplicities, feasibility and a compressed
assembly have polynomial bit complexity; expanding the placements costs
the output size.
\end{proposition}
\begin{proof}
Reject immediately if $q<L$, or if a complete box is requested and $q<abc$.
Use $L=8+4((a-2)+(b-2)+(c-2))$ and capped nonnegative arithmetic
for these tests, recording whether a demand exceeds $q$. Oversized demands
need not be represented in a word.
Classify each source among the 75 varieties by testing its 24 proper
rotations, recording both its variety and a rotation to the representative.
This takes $O(q)$ time and gives 75 multiplicities and lists of actual copies.

Test each target variety with each distinct assignment of the three side
lengths to its coordinate axes. There are at most six assignments, hence
at most 450 configurations. When exactly two side lengths agree, three
assignments suffice, giving 225 configurations; when all three agree,
only 75 are needed. Every physical target is a proper rotation of one
of the 75 representatives, and every proper rotation permutes the three
coordinate axes. Bringing the target to its representative therefore
permutes the side-length assignment. Sign changes only reverse positions
along an edge; they introduce no additional demand pattern. This proves
that the listed configurations cover every assembly.

For each configuration, use a flow network with 75 source-variety nodes
and at most twenty requirement nodes: eight corners of demand one and
twelve geometric edges whose demands are their assigned side lengths
minus two. Omit zero demands. Add an arc from the network source to each
variety with capacity its multiplicity, and an arc from each requirement
to the sink with capacity its demand. Connect a variety to a requirement
exactly when it fits, with capacity $q$. There are at most 97 vertices,
including source and sink. Identical requirements may be merged.

An integral flow of value $L$ saturates every requirement and gives the
number of copies of each variety to place there. Conversely, any frame
induces such a flow. A shortest-augmenting-path max-flow algorithm has a
number of arithmetic operations bounded in terms of the network size,
independently of the capacities~\cite{EdmondsKarp}. Here the network size
and the number of configurations are constants. Thus all flow tests take
$O(1)$ word operations, or polynomial time in the bit lengths for binary
input. If every test fails, no frame exists.

For binary input, retain the flow counts and the chosen rotations as the
compressed frame assembly. For a complete box, also record counts of unused
varieties and their rotations for each face-interior region and the interior;
consecutive positions in a fixed coordinate order specify their placements.

Expand a successful flow into $L$ distinct source copies and positions.
A precomputed proper rotation for each compatible corner or edge,
composed with the recorded source rotation, gives each placement's
orientation. This takes $O(L)$ time. A complete box exists exactly when a
frame exists and $q\ge abc$: fill face interiors with unused copies
rotated to expose the required single colour, and fill the interior
arbitrarily. Writing these placements takes $O(abc)$ time.
After the initial rejection test, the number of placements is at most $q$,
so both unsuccessful and successful inputs take $O(q)$ time.
\end{proof}

\section{Support and extremal corner obstructions}\label{sec:support}
Let $M(k)$ be the least number of cubes guaranteeing a corner solution when
the collection contains at most $k$ varieties. We determine these thresholds
and classify all fourteen-cube obstructions into 56 symmetry classes. Write $K(X)$ for the set of the eight distinct cyclic corner types of $X$.

\paragraph{Directed corners.}
Write $V=\col$ and encode a tricoloured cyclic triple $(i,j,k)$ by the complementary
ordered pair $ab$ for which $(a,b,i,j,k)$ is an even permutation of $V$.
Cyclically rotating the triple preserves $ab$; reversing it gives $ba$.
For example, $013\mapsto42$ and $031\mapsto24$.
Write $b(r,p)$ for the bicoloured corner $rrp$.
The tricoloured corners of an adjacent-repeat variety form a cut
\[
 C(S)=S\times(V\setminus S),\qquad |S|\in\{2,3\}.
\]
Its smaller side is a pair $P$, its repeated colour is $r\notin P$, and
its other corners are $b(r,p)$ for $p\in P$. The pair, repeated colour and
sign determine a unique adjacent-repeat variety. Call $C(P)$ positive and
$C(V\setminus P)$ negative. For example, $(0,1,0,2,3,4)$ has cut $C(34)$
and bicoloured corners $b(0,3),b(0,4)$. Colour permutations give all adjacent
varieties; odd permutations also reverse the arcs. A string such as $34$
in $C(34)$ denotes $\{3,4\}$.
An opposite-repeat variety with singleton opposite pairs $P,Q$ has arcs
$(P\times Q)\cup(Q\times P)$, a bidirected $K_{2,2}$ omitting its repeated
colour.

The identity
\[
 C(S)\cap C(T)=(S\cap T)\times\bigl(V\setminus(S\cup T)\bigr)
\]
gives the following tricoloured intersection sizes for smaller pairs $P,Q$:
\[
\begin{array}{c|ccc}
 |P\cap Q|&2&1&0\\\hline
 \text{same sign}&6&2&0\\
 \text{opposite signs}&0&1&4
\end{array}
\]
There are additionally $|P\cap Q|$ shared bicoloured corners when the
repeated colours agree, and none otherwise. In particular, a singleton
full intersection is tricoloured and joins opposite signs with different
repeated colours. By Lemma~\ref{lem:cube-incidence}, a pair involving an
opposite-repeat variety shares at least two corners; two opposite varieties
sharing exactly two corners share one bidirected edge.

\begin{lemma}\label{lem:disjoint-pair}
Four copies of $A$, together with any four sources individually
corner-disjoint from $A$, can build an opposite-repeat target.
\end{lemma}
\begin{proof}
The anchor and all four other sources are adjacent-repeat. Reflect the entire instance
if necessary so that $A$ has cut $C(P)$, $|P|=2$, and put $R=V\setminus P$.
Each disjoint source has cut $C(R)$ or $C(Q)$ for a pair $Q\subset R$.
Choose $Q$ maximizing frequency among all three pair-cut classes,
including those of frequency zero. Four $A$ copies fill
$P\times Q$ of the opposite target with singleton pairs $P,Q$.
On $Q\times P$, sources of classes $C(Q),C(R)$ are unrestricted; each other
pair class fits one two-position row. Neither row-only class occurs more
than twice, by maximality of the chosen class. Place them in their rows
and fill the remaining positions with the unrestricted sources.
\end{proof}

Consequently, eleven sources containing seven copies of one variety solve:
one of the other four sources sharing a corner completes the seven-copy
target; otherwise all four are disjoint and the lemma applies.

\begin{samepage}
\begin{theorem}[Support thresholds]\label{thm:support}
For every integer $k\ge1$,
\[
 M(k)=\begin{cases}8&k=1,\\13&k=2,\\15&k\ge3.\end{cases}
\]
Three is therefore the minimum number of varieties in a fourteen-cube obstruction.
\end{theorem}
\end{samepage}
\begin{proof}
The one-variety case is immediate. Thirteen sources in two varieties include
seven of one variety, so the preceding consequence gives the upper bound.
For the lower bound take six copies each of the original $B,C$ from
Lemma~\ref{lem:lower}. Their corner union supports only $B,C$: removing
$A$ from that lemma's three-variety union cannot introduce another target,
and $A$ has five corners absent from both. The sole shared corner is $042$,
so either remaining target requires seven copies of its own variety.
Thus $6B+6C$ fails. For $k\ge3$, Theorem~\ref{thm:main} and
Lemma~\ref{lem:lower} give the matching bounds.
\end{proof}

\begin{theorem}[Multiplicity bound]\label{thm:multiplicity-five}
Every fourteen-cube obstruction has maximum multiplicity at most five.
\end{theorem}
\begin{proof}
The seven-copy case follows above. Suppose there are exactly six copies
of $A$ and eight other sources. Two others fitting distinct $A$ corners
complete $A$; four disjoint others invoke Lemma~\ref{lem:disjoint-pair}.
In a failure, therefore, at most three others are disjoint and at least
five meet $A$, all in the same singleton corner $k$.

The singleton intersection implies that $A$ is adjacent-repeat, since
an opposite-repeat source shares at least two corners with every variety.
Normalize the cut of $A$ to $C(P)$ with $P=\{p,p'\}$, and put $R=V\setminus P$.
The intersection table makes $k=pq$ for some $q\in R$ and forces every
meeting source to have cut
\[
 C(T),\qquad T=\{p\}\cup(R\setminus\{q\}).
\]
There are at most three varieties with this common cut. Reserve two
identical $B$ copies for its bicoloured corners, set aside any three further
common-cut copies, and reserve one $A$ copy for $k$. A disjoint source's
intersection with $C(T)$ is
\[
\begin{array}{c|c}
 \text{source cut}&\text{intersection with }C(T)\\\hline
 C(R)&(R\setminus\{q\})\times\{p'\}\\
 C(R\setminus\{q\})&(R\setminus\{q\})\times\{p',q\}\\
 C(\{q,r\}),\ r\in R\setminus\{q\}&\{rp'\}
\end{array}
\]
and always avoids $k$. Exactly three of the eight non-$A$ copies remain.
Each meets $C(T)\setminus\{k\}$: a common-cut copy fits all five positions,
and the displayed intersections for disjoint sources are nonempty.
If two remaining copies fit distinct corners there, use them and fill the
other three positions with the set-aside common-cut copies. Together with
the two reserved $B$ copies and the $A$ at $k$, this completes $B$.

Otherwise the three nonempty compatibility sets are one common singleton.
Indeed, a set containing two corners can be paired at distinct corners
with any other nonempty set; two different singleton sets also give such
a pair. None of the three remaining copies therefore has the common cut.
They are all disjoint from $A$, and the table identifies their shared singleton
as $rp'$. They hence have cut $C(Q)$ with $Q=\{q,r\}$. Retarget to the opposite
variety with singleton pairs $P,Q$: four $A$ copies fill $P\times Q$;
three disjoint sources and one $B$ at $rp'$ fill $Q\times P$.
Every case gives an assembly, independently of the fifteen-cube theorem.
\end{proof}

For classification, equivalence permits common colour relabelling and
simultaneous reflection of the entire collection. Reflection is not an
additional move for an individual source. In directed notation this is
arbitrary vertex relabelling and independent global arc reversal.

\paragraph{The generalized family.}
Let $A$ be the opposite variety with singleton pairs $\{1,2\},\{3,4\}$.
For $r\in\{2,3,4\}$, let $B_r$ have cut $C(01)$ and repeat $r$;
for $s\in\{1,2,4\}$, let $C_s$ have cut $C(124)$ and repeat $s$.
In the notation of Lemma~\ref{lem:lower}, $B_2=B$ and $C_1=C$.

\begin{samepage}
\begin{corollary}\label{cor:extremal-family}
With the same $A,B_r,C_s$, every collection
\[
 4A+\sum_{r\in\{2,3,4\}}x_rB_r+\sum_{s\in\{1,2,4\}}y_sC_s,
 \qquad \sum_r x_r=\sum_s y_s=5,
\]
where the counts are nonnegative integers, is an obstruction if and only if
$x_2y_2=x_4y_4=0$.
\end{corollary}
\end{samepage}
\begin{proof}
When $x_2y_2=x_4y_4=0$, the two groups have disjoint repeated-colour supports.
Their tricoloured union is contained in that of $A$, $C(01)$ and $C(124)$,
which misses the arcs $01,21,30,34$. Its bidirected edges are
$02,04,13,14,23,24$. No four-cycle passes through $0$, since its neighbours
$2,4$ have no second common neighbour; on the other four vertices the only
four-cycle is $A$. Thus $A$ is the only covered opposite-repeat target.
For an adjacent target, the bicoloured corners determine an active $B_r$ or
$C_s$, up to reversing its cut. The reversed cuts require absent arcs
$21,01$, respectively. Each remaining target has the following positions
private to its indicated source group:
\[
\begin{array}{c|l|c|c}
 \text{target}&\text{private positions}&\text{demand}&\text{supply}\\\hline
 A&24,31,32,41,42&5&4\\
 B_r&02,03,04,12\text{ and both bicoloured corners}&6&5\\
 C_s&10,20,40,43\text{ and both bicoloured corners}&6&5
\end{array}
\]
All targets therefore fail. Missing varieties within either group can only
remove suppliers.
Conversely, suppose both groups contain repeat $r\in\{2,4\}$. Build $B_r$:
reserve one $B_r$ at $b(r,1)$ and one $C_r$ at $b(r,0)$; the other four
$B$-group copies fill $02,03,04,12$, and two $A$ copies fill $13,14$.
These are eight distinct sources, giving a solution.
Taking $y_1=5$ gives a 21-member
subfamily. The general family also contains, for example,
$4A+2B_2+3B_3+2C_1+3C_4$, whose maximum multiplicity is four.
\end{proof}

\subsection{The complete fourteen-cube classification}\label{sec:classification14}
The preceding family accounts for most, but not all, extremal obstructions.
There are two further forms, both using six varieties. Throughout this
subsection equivalence means common colour relabelling and optional
simultaneous reflection of the collection. A labelled collection keeps the
five colour names fixed; identical physical copies remain indistinguishable.

\paragraph{An all-adjacent family.}
Choose a colour $o$, an ordered partition $P,Q$ of $V\setminus\{o\}$ into
pairs, and a derangement $\rho$ of those four colours. Take one copy of each
repeat-$o$ variety with cuts $C(P)$ and $C(P\cup\{o\})$. For each $v\in P$,
take three copies with cut $C(\{v,o\})$ and repeat $\rho(v)$; for each
$v\in Q$, take three copies with cut $C(V\setminus\{v,o\})$ and repeat
$\rho(v)$. The condition $\rho(v)\ne v$ makes every variety well defined.
These collections have multiplicities $(3,3,3,3,1,1)$.

Their tricoloured union omits exactly $Q\times P$. Its bidirected graph is
the two triangles on $P\cup\{o\}$ and $Q\cup\{o\}$, sharing only $o$.
It has no four-cycle, so no opposite-repeat target is covered. For any
repeat other than $o$, the bicoloured corners fix the smaller pair of its
unique three-copy variety; the reverse cut requires a missing arc.
For repeat $o$, a smaller pair crossing $P,Q$ also requires a missing arc
in either orientation. Thus precisely the six source varieties are covered.

For $v\in P$, with $w$ the other member of $P$, the three-copy target's
private arcs are $vw,ow$. For $v\in Q$, with $w$ the other member of $Q$,
they are $wv,wo$. Its two bicoloured corners are also private, since $\rho$
is bijective. Each three-copy variety therefore faces four private positions, and each
singleton faces its two private bicoloured positions. Every target fails.

The colour $o$ is recovered from the two singleton varieties, and the
missing cut recovers $P,Q$ up to reversal. The eight-element partition
stabilizer acts on $\rho$ by conjugation. For $o=4$, $P=\{0,3\}$ and
$Q=\{1,2\}$, its four orbits are represented by
\[
\begin{array}{c|c|r}
 \text{type}&\rho&\text{labelled orbit size}\\\hline
 \text{within-pair transpositions}&(0\ 3)(1\ 2)&30\\
 \text{cross-pair transpositions}&(0\ 1)(3\ 2)&60\\
 \text{alternating four-cycle}&(0\ 1\ 3\ 2)&60\\
 \text{nonalternating four-cycle}&(0\ 3\ 1\ 2)&120
\end{array}
\]
The normalized orbit sizes are $1,2,2,4$, accounting for the nine
derangements. There are $5\binom42=30$ ordered templates, giving 270
labelled collections in these four classes.

\paragraph{A mixed exception.}
The remaining form is the following single collection, in the face order
$(+x,-x,+y,-y,+z,-z)$:
\[
\begin{array}{c|c|c|c}
 \text{variety}&\text{face tuple}&\text{copies}&\text{private positions}\\\hline
 X_0&(0,1,0,2,3,4)&5&6\\
 X_1&(0,4,1,2,3,1)&1&2\\
 X_2&(0,4,1,2,3,2)&1&2\\
 X_3&(0,4,1,3,3,2)&1&2\\
 O&(0,4,1,2,3,3)&3&4\\
 Y&(0,4,1,4,3,2)&3&4
\end{array}
\]
Only $O$ is opposite-repeat. The arc union misses $04,21,23,34$.
Its bidirected edges are
\[01,02,03,13,14,24.\]
The only four-cycle is
$0\!-\!1\!-\!4\!-\!2\!-\!0$, corresponding to $O$. For each repeated colour,
exactly two bicoloured corners occur. They fix the listed adjacent variety
up to reversal, and every reverse requires a missing arc. These six
varieties are therefore exactly the covered targets. The private
tricoloured positions are $30,31,32,40$ for $X_0$, none for $X_1,X_2,X_3$,
$10,14,20,24$ for $O$, and $12,13$ for $Y$; every adjacent target also has
two private bicoloured positions. Each target needs one more copy than is
available. The collection fails and its labelled orbit has size 240.

\begin{theorem}[Fourteen-cube obstructions]\label{thm:classification14}
Every fourteen-cube obstruction is equivalent to a member of exactly one
of the following forms:
\begin{enumerate}
 \item the failing collections of Corollary~\ref{cor:extremal-family};
 \item the all-adjacent derangement family above;
 \item the mixed exception above.
\end{enumerate}
There are respectively $51,4,1$ symmetry classes, hence 56 in total.
Their distribution by number of varieties is
\[
\begin{array}{c|rrrr|r}
 \text{varieties}&3&4&5&6&\text{total}\\\hline
 \text{classes}&5&20&26&5&56\\
 \text{labelled collections}&840&4800&5280&510&11430.
\end{array}
\]
\end{theorem}
\begin{proof}
\emph{Failure and orbit counts.} The preceding arguments prove failure of all three forms. In the first
form, there are 91 distributions satisfying the disjoint-repeat condition.
The only residual nonidentity symmetry sends
\[
 (x_2,x_3,x_4;y_1,y_2,y_4)
 \longmapsto (y_4,y_1,y_2;x_3,x_4,x_2).
\]
It fixes 11 distributions: $y_4=x_2$, $y_1=x_3$, $y_2=x_4$ and
$x_2x_4=0$. To refine the count by support, let $n$ count normalized
distributions and $f$ those fixed by this involution:
\[
\begin{array}{c|rr|r|r}
 \text{varieties}&n&f&\text{classes }(n+f)/2&\text{labelled }120n\\\hline
 3&7&3&5&840\\
 4&40&0&20&4800\\
 5&44&8&26&5280\\\hline
 \text{total}&91&11&51&10920
\end{array}
\]
With one active repeat in each group there are $3\cdot3-2=7$
allowed pairs. Support sizes $(1,2)$ and $(2,1)$ in the two groups each
give $5\cdot4=20$ distributions. Sizes $(1,3)$ and $(3,1)$ each give
$\binom42=6$, while $(2,2)$ gives $2\cdot4^2=32$.
The fixed-point equations give three distributions of support three and
eight of support five. A fixed distribution has stabilizer of order two
in the 240-element symmetry group; a nonfixed one has trivial stabilizer.
Thus the labelled count in each row is
$120f+240(n-f)/2=120n$.
The other two forms contribute $270+240=510$ labelled collections,
all of support six. The three
forms cannot be equivalent, since their opposite-repeat totals are
respectively four, zero and three.

\emph{Completeness by certificates.} The construction of
Proposition~\ref{prop:cover} applies unchanged to fourteen sources: its
anchor bounds are independent of the total, and a distinct all-adjacent
collection still has the eleven sources needed by Lemma~\ref{lem:shared}.
Theorem~\ref{thm:multiplicity-five}, independently of
the fifteen-cube threshold, removes the eight roots with anchor
multiplicity six or seven. The remaining 349 roots use total fourteen.
Exactly seven roots contain the 81 explicit terminal count vectors.
For 329 empty roots, Lemma~\ref{lem:projection} at $N=14$ reduces the
problem to exclusion: 133 use strictly smaller projected totals between
9 and 13, while 196 use $\lambda=b$, retaining total fourteen.
For the other thirteen empty roots, zero-budget projection gives a vector
$y\le x$ of total between eight and eleven. Complete coverage certificates
place $y$ in a list of 710 smaller cores. For each core $c$, an exclusion
certificate rules out every fourteen-copy vector between $c$ and the
original upper bounds, with the original Hall budget. Additional copies
are allowed in every coordinate, not only in the deleted budget set.
The seven nonempty roots are enumerated. In addition to the exclusion, refinement and splitting rules,
the enumeration checker
accepts an exact singleton box only when its vector occurs in the terminal
list. Thus every admissible vector in every root belongs to that list.
Each terminal is carried to one of the 56 representatives by an explicit
common colour/reflection symmetry. Separate finite checks verify the
Hall deficiencies, the full symmetry group and pairwise inequivalence.
The Lean endpoint establishes equivalence to exactly one of 56 concrete
representatives. The geometric arguments above and a separate normal-form
and orbit audit identify their union with the three stated forms and give
the displayed labelled and support counts.
\end{proof}

In particular, any fourteen-cube collection using at least seven varieties solves. The all-adjacent obstructions
are exactly the derangement family.

\paragraph{The threshold by deletion.}
The classification also gives a short proof of Theorem~\ref{thm:main},
independent of the fifteen-cube exclusion archive. Suppose an unsolvable fifteen-cube pool existed. Every deletion
would be a classified fourteen-cube obstruction. If all sources were
adjacent-repeat, every deletion would have profile $(3,3,3,3,1,1)$.
A variety occurring three times in one deletion had multiplicity three or four in the
original pool. Deleting from that variety in the first case, or from
another variety in the second, leaves multiplicity two or four, both
impossible.

Otherwise there is exactly one opposite-repeat variety $A$: two distinct
ones could both be retained by a deletion. There are adjacent sources as
well, since every classified obstruction has at most four opposite copies.
Deleting an adjacent copy shows that the multiplicity of $A$ is three or
four; deleting an $A$ shows that one less is also three or four. Hence it
is four. Deleting an $A$ gives the mixed exception, so the adjacent
multiplicities in the original pool are $(5,3,1,1,1)$. Delete from the
five-copy variety. The resulting obstruction has four opposite copies
and six varieties, whereas the first form has at most five varieties.
This final contradiction proves the fifteen-cube upper bound.

\begin{theorem}[Three-variety obstructions]\label{thm:three-variety-classification}
Up to this equivalence, the fourteen-cube obstructions using exactly three
varieties are precisely five collections $4A+5B_r+5C_s$. The varieties are those of Corollary~\ref{cor:extremal-family};
Class I is the original illustrated obstruction. Representatives are
\[
\begin{array}{c|ccccc}
 \text{class}&\mathrm{I}&\mathrm{II}&\mathrm{III}&\mathrm{IV}&\mathrm{V}\\\hline
 r&2&2&3&3&4\\
 s&1&4&1&2&2
\end{array}
\]
\end{theorem}
\begin{proof}
The other two forms in Theorem~\ref{thm:classification14} have six varieties.
A three-variety member of the first form must concentrate each five-copy
group on one variety, giving $4A+5B_r+5C_s$ with $r\ne s$.
Corollary~\ref{cor:extremal-family} proves failure for all seven such pairs.
A symmetry between normalized collections fixes the unique
four-copy variety $A$, hence fixes $0$ and preserves its two unordered
pairs. Without arc reversal it fixes both cuts, hence every vertex.
With reversal it exchanges the cuts and is $\sigma=(1\ 3)(2\ 4)$.
It sends $(r,s)$ to $(\sigma(s),\sigma(r))$, pairing $(2,1)$ with $(3,4)$
and $(3,2)$ with $(4,1)$, while fixing $(2,4),(3,1),(4,2)$.
This gives exactly the five inequivalent representatives displayed.
\end{proof}
This displayed proof uses the complete classification. The formal endpoint
instead has an independent proof without interval certificates
(Appendix~\ref{app:extremal}); the repository also retains the elementary
necessity argument in \path{paper/three-variety-necessity.tex}.

\section{Universal collections}\label{sec:universal}
Universal sets for four-colour cubes were studied in~\cite[Section~6]{BES}.
A collection is \emph{universal} if, for every five-colour target variety,
eight of its copies can form a corner solution of that variety. The chosen
copies and their placements may depend on the target. The palette is fixed,
and only proper rotations are allowed, as before.

\begin{theorem}\label{thm:universal}
The minimum size of a universal collection is $15$, attained by fifteen
distinct adjacent-repeat varieties. Requiring only the sixty adjacent-repeat
targets already forces this minimum.
\end{theorem}
\begin{proof}
For each colour $r$, universality requires all four bicoloured corner types
$b(r,p)$, $p\ne r$. Only adjacent-repeat sources repeating $r$ can supply
them, and each such source supplies exactly two. If there were at most two
such copies, covering all four types would force exactly two copies with
disjoint pairs of types. A target whose bicoloured pair equals either pair
would then require two copies from a pool of one. Thus at least three
adjacent-repeat sources are needed for each of the five repeated colours,
giving the lower bound $15$. Any universal collection of size fifteen has
exactly three adjacent-repeat sources of each repeated colour and no
opposite-repeat sources.

For the upper bound, use the directed-corner notation of
Section~\ref{sec:support} and read the colours modulo $5$. For every $r$ and
$p\notin\{r,r+1\}$, take the positive adjacent-repeat variety with repeated
colour $r$ and smaller pair $\{r+1,p\}$. These are fifteen distinct varieties.
For each $r$, their bicoloured pairs form a three-edge star on the other
four colours, so any two required bicoloured corners can be assigned to
distinct sources.

Represent each source by its smaller pair in an auxiliary multigraph on the
five colours. Pairs consecutive in the colour cycle occur once and the other
pairs twice. Every vertex therefore has degree six, and every pair has
multiplicity at most two. A source supplies the tricoloured corner $uv$
exactly when its pair contains $u$ but not $v$. Hence one arc has at least
four neighbouring sources. Two distinct arcs have at least six: if their
tails agree, their neighbourhood union contains all six incident sources;
otherwise each has at least four neighbours and their intersection has at
most two.

The tricoloured corners of any target have at most four tails and at most
three arcs per tail. A set of at least five such corners therefore contains
two arcs with the same tail and one with a different tail. Writing $u$ for
the common tail and $w\ne u$ for the third tail, a source common to the
six-source star and the third neighbourhood must have smaller pair $\{u,w\}$.
Their intersection therefore has size at most two, and their neighbourhood
union has size at least $6+4-2=8$. Thus a set of $k$ tricoloured target corners
has at least
\[
\begin{array}{c|ccc}
 k&1&2\text{--}4&5\text{--}8\\\hline
 \text{neighbouring sources}&4&6&8
\end{array}
\]
sources. For an opposite-repeat target these bounds imply every Hall
inequality. For an adjacent-repeat target, a Hall set with $k\ge1$
tricoloured corners has at most $k+2$ positions, and $k\le6$; the same bounds
again suffice. Sets containing only bicoloured corners were handled by the
star construction. Hall's theorem completes every target.
\end{proof}

Both bounds are independent of the certified fifteen-cube corner theorem.

\begin{samepage}
\begin{corollary}\label{cor:universal-structure}
Every minimum universal collection consists of fifteen distinct adjacent-repeat
varieties. For each repeated colour, their three smaller pairs form a spanning
tree on the other four colours.
\end{corollary}
\begin{proof}
There are exactly three adjacent-repeat sources of each repeated colour $r$.
Their smaller pairs must cover the other four colours. If two pairs coincide,
the third must be disjoint from them; a target requiring the two bicoloured
corners of that third pair would have only one supplier. Thus the three pairs
are distinct and cover four vertices, so they form a spanning tree. In
particular, the sources are distinct varieties. The construction above chooses
a star for each of these trees.
\end{proof}
\end{samepage}

\section{Formal verification}\label{sec:formal}
The development uses Lean~4 and mathlib~\cite{Lean4,mathlib}, both at
\texttt{v4.35.0}, with the physical model and palette-independent geometry of
\texttt{colour-cubes-core}~\cite{ColourCubes}. It connects arbitrary physical
cubes to the catalogue, Hall deficiencies, the complete root cover and the
certified exclusions. The cuboid deductions apply the verified corner theorem.
The following table distinguishes the proof scopes; ``comparison'' means the
separate Mathlib-only statement interface, accepted by both NanoDa and Lean's
standalone kernel.
The certificate column includes dependencies: the cuboid deductions use the
certified corner theorem, and the symbolic classification uses the certified
exhaustion by concrete representatives.
\begin{center}
\small
\begin{tabular}{p{.52\linewidth}ccc}
\toprule
Result & Lean & \shortstack{Uses interval\\certificates} & Comparison\\
\midrule
Corner, cuboid and support thresholds & Yes & Yes & Yes\\
Multiplicity bound, three-variety classification and obstruction family & Yes & No & Yes\\
Fourteen-cube classification: 56 concrete classes & Yes & Yes & Yes\\
Symbolic $51+4+1$ forms and labelled counts & No & Yes & No\\
Universal minimum and cyclic construction & Yes & No & Yes\\
Minimum-universal tree structure (Corollary~\ref{cor:universal-structure}) & Yes & No & No\\
Construction complexity and Domino observation & No & No & No\\
\bottomrule
\end{tabular}
\end{center}
In namespace \path{FiveColour.Puzzle}, the unconditional endpoints
\path{box_frame_threshold} and \path{complete_box_threshold} are exported
by \path{Solution.lean}. They use the physical box definitions and
proper-rotation bridges. The sixteen-claim comparison interface describes
physical copies, proper rotations and exposed faces without catalogue indices.
The symbolic forms and labelled counts are proved here
and checked by the separate normal-form audit. The deletion deduction is a
manuscript argument; the exported threshold retains its separate certificate proof.

Appendix~\ref{app:verification} gives the soundness and audit details.
Appendix~\ref{app:reproduction} pins the proof artifact and gives separate
commands for full verification and external comparison, together with the
scope of the retained execution records.

\section{Remaining questions}
Does $N_5=15$ admit a short elementary proof, replacing the finite
certificates used here? Boxes with a side of length one also fall outside
the model, since a source there exposes opposite faces; their thresholds
remain open.

The \emph{Domino condition}, requiring touching interior faces to agree
\cite[Section~8]{BES},
changes the guarantee fundamentally. For any fixed $a,b,c\ge2$, arbitrarily
many copies of one adjacent-repeat variety cannot assemble a Domino frame
or box. To see this, write that variety as $D=(r,p,r,q,s,t)$, with the five
colours distinct. The corner encoding in Section~\ref{sec:support} determines
a variety from its eight distinct corner types. An identical-source pool
can therefore reproduce only $D$, up to a common proper rotation: containment
of its eight corner types forces equality. Along the edge common to
the $p$- and $q$-faces, every source must align its unique $p$ and $q$ faces
with the same two perpendicular directions. This fixes its proper orientation.
Consecutive copies then meet with colour $s$ against colour $t$, which differ.
The edge contains at least two cubes and is present in both a frame and a
complete box. Thus there is no finite threshold for arbitrary
multisets under the Domino condition. This observation concerns a different
model and is not included in the Lean interface; its universal-collection
questions are left for separate investigation.

\section*{AI disclosure}
GPT-6-Astra (OpenAI), used through Codex, developed the arguments, computational
search, verification programs, Lean formalisation and manuscript under the
author's direction. Claude Opus 5.5 (Anthropic), used through Claude Code,
contributed illustrations, the migration to the shared
\path{colour-cubes-core} library, and review and editing of the manuscript.
The author initiated and directed the research and takes responsibility for
the content.
The inherited geometry has its own provenance in the pinned dependency.
Automated checks and AI review are not independent human peer review.

\appendix
\section{Verification and reproduction details}\label{app:verification}
\subsection{Finite certificates}
The repeated-variety cases have the following counts,
totalling 244.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Anchor / maximum multiplicity & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
Adjacent-repeat & 72 & 55 & 31 & 14 & 4 & 1\\
Opposite-repeat & 26 & 21 & 11 & 6 & 2 & 1\\
Total & 98 & 76 & 42 & 20 & 6 & 2\\
\bottomrule
\end{tabular}
\end{center}

Of the 279 remaining roots, 277 admit an exclusion certificate with $\lambda=0$. The other two, original
cases 68 and 69, use $\lambda=1$ and $G=12$. Their $\lambda=0$, $G=11$ problems actually
have solution-free collections, supplied and checked by physical matching in
the projected manifest. The projected totals range from 9 to 15. The 101 roots
whose original budget was zero retain their original problem statements.

The projected archive contains 298,167 instructions. Every certificate header
is checked against its exported root case. Eighty
negative controls are rejected, including all 77 possible direct closing
claims against a separate $G=11$ fixture, not a $G=15$ root problem.
This fixture is a known solution-free eleven-cube collection: it satisfies
its total, fixed anchor count, coordinate bounds and zero root budget, and
fails all 75 targets by physical matching. It is \path{data/q5-distinct-known-control.txt}; its regeneration and witness
checks are in \path{scripts/check_five_colour_distinct.py}.

\subsection{Lean implementation}
Lean proves completeness and uniqueness of the 75 varieties and checks all
45,000 corner-compatibility bits using the shared corner--rotation theorem.
The lower bound uses 75 deficient corner sets: 72 singletons and three
sets of sizes 5, 6 and 6. Its theorem is
\path{FiveColour.Physical.lower_bound} in \path{FiveColour/LowerBound.lean}. In the formal proof, this replaces the elementary
target classification in Lemma~\ref{lem:lower}; catalogue completeness and
rotation transport extend the result to every physical target.

The upper-bound formalisation follows the Hall reduction, symmetry
transport, anchor selection and shared-corner argument. Finite checks
verify capacities, cover representatives and the reduction from 357 roots
to 279. The deletion step is \path{FiveColour.Physical.root_projection}
in \path{FiveColour/RootProjection.lean}. The shared
\texttt{ProjectionBridge.lean} module identifies the full admissibility
predicate: coordinate bounds, total, budget and all Hall-cut families.

For efficient replay, Lean proves soundness of a packed implementation of
the interval checker. For multiplicities $0\le x_i\le7$, index the varieties
by $0,\ldots,74$ and put
\[
 P(x)=\sum_{i=0}^{74}x_i B^i,\qquad
 W(S)=\sum_{i\in S}B^{74-i},\qquad B=1024.
\]
Then
\[
 x(S)=\left\lfloor\frac{P(x)W(S)}{B^{74}}\right\rfloor\bmod B.
\]
Every coefficient in the product is at most $75\cdot7<1024$, so no carry
can affect this coefficient extraction. Lean proves the identity, decoding,
coordinate updates and equivalence with the integer inequalities, and
checks all 19,125 neighbourhood weights. The evaluator in
\path{FiveColour/PackedFast.lean} computes digit places directly as powers;
Lean proves it equal to the original evaluator on every certificate.
The helpers in \path{FiveColour/PackedComputations.lean} prove that
containment in the packed all-seven digit mask establishes bounded digits
and exact reconstruction. A second helper converts a neighbourhood mask
to its reversed base-1024 weight by consuming successive low bits. These
helpers discharge the original validity and calibration propositions.

For larger certificate cases, the generated checker specialises the cut
families to the initial root. It discards alternatives that fail
\eqref{eq:possible}, removes fixed coordinates (subtracting their mass from
the right-hand side), and merges equal remaining neighbourhoods by keeping
the largest right-hand side. An alternative is also discarded if it implies
a weaker retained alternative. Each original feasible cut has a checked witness
pointing to a weaker replacement. Concretely, a cut $x(C)\le b_C$ may
be replaced by $x(D)\le b_D$ when
\[
 D\subseteq C,\qquad b_C+\ell(D)\le b_D+\ell(C).
\]
Indeed $x(C\setminus D)\ge\ell(C\setminus D)$ for vectors in the root.
Replacement weights are calibrated in the kernel. The theorem \path{FiveColour.Packed.excludes_of_covered} in
\path{FiveColour/PackedPruning.lean} transfers the resulting exclusion back
to the original families at the root; it does not assume that intermediate
split boxes are contained in that root. Small cases retain the original
families to avoid the additional validation cost.

The 279 certificates are split into 2,926 chunks of at most 128
instructions. Composition requires exact boundary-vector agreement and a
proof for every referenced box; the exporter is untrusted. All chunks and
their final assembly have passed kernel checking. The case mapping and
certificate hashes are in \path{data/q5-projected-root-manifest.json}.
The generated module \path{FiveColour/ProjectedChunks/Threshold.lean}
proves the unconditional theorems \path{threshold15} and
\path{sharpThreshold15}. Both lie in namespace
\path{FiveColour.Packed.ProjectedChunks}.

The cuboid proof in Lean follows Lemma~\ref{lem:eight-common-missing}.
The cube exports, such as \path{frame20}, specialise the cuboid theorems.
The equivalences in \path{FiveColour/CubeBoxBridge.lean} identify the cube
and equal-side cuboid position models, preserving exposed faces and physical
placements. Cube completion likewise reuses rectangular completion, whose
generic construction is adapted from~\cite{FourToThree}; no theorem of that
paper is used. The auxiliary eleven-cube missing-pair lemma remains in
\path{FiveColour/RingEleven.lean}, with its multiplicity argument proved
without enumerating collections.

The small-support proofs in \path{FiveColour/SmallSupport.lean} check pair
witnesses directly, without reducing them to five colour orbits.

The full cuboid classification is formalised in
\path{FiveColour/BoxThresholds.lean}. In namespace
\path{FiveColour.Physical}, \path{box_frame_threshold_iff} and
\path{box_threshold_iff} give necessary and sufficient pool sizes for
arbitrary side lengths at least two, assuming
\texttt{Threshold15}. \path{Solution.lean} discharges this assumption and
exports the unconditional \path{FiveColour.Puzzle} theorems
\path{box_frame_threshold} and \path{complete_box_threshold}.

The rectangular model and completion are in
\path{FiveColour/BoxModel.lean}; compatibility is connected to proper
rotations, and axis assignments are realised by proper rotations.
\path{FiveColour/EightPlusThree.lean} proves the physical prescribed-family
lemma. Its proof uses a failed Hall set to obtain the small cover directly,
as in Lemma~\ref{lem:eight-common-missing}; signed projection and small matching
patterns are checked in the kernel. The weighted bounds and upper deductions
are in \path{FiveColour/WideFrames.lean}, \path{FiveColour/RodFrames.lean}
and \path{FiveColour/StripFrames.lean}. The thin-box proofs formalise both
concentration and switching targets, including the equality cases of the
affine geometric bounds. Directional profiles are checked for the two
canonical target varieties; proved colour and rotation transport covers
all targets, including their corner, edge and axis labels. The small
half-mask matching step uses greedy selection after single-mask checks.
\path{FiveColour/BoxLowerBound.lean} proves the
uniform three-variety obstruction for every shape and orientation.
A separate C++ audit reconstructs the geometry and checks these profiles.

\subsection{Extremal obstructions}\label{app:extremal}
The multiplicity bound, three-variety classification and generalized
obstruction family have separate physical Lean proofs, independent of
\path{Threshold15} and the interval replay.

\path{ExtremalMultiplicity.lean} uses the anchor lemma and explicit corner
allocations for small grouped inventories. The allocation theorem reserves
distinct physical copies, and kernel checks validate both the assignments
and the filtered weak-composition lists. Four disjoint sources are handled
first by a separate lemma, leaving 2,702 six-copy inventories and 35
four-disjoint inventories. Their geometry uses 300 shared disjoint-group
masks and 24 optional singleton references; other masks reuse the incidence
data. The main-text proof instead uses the directed-cut intersection
calculation and a uniform reservation argument.

For the three-variety classification, the multiplicity bound forces
$(4,5,5)$. Normalizing the four-copy variety to one of the two anchor types
leaves $2\binom{74}{2}=5,402$ candidates. The coverage/private-position
criterion solves 5,143 at one of their own source targets, and the existing
four-plus-four lemma solves another 199 with a disjoint pair. Kernel checks
prove that the residual list covers both anchor kinds: it has 60 records,
comprising four positive target witnesses and 56 symmetry witnesses. A shared uniform Hall
argument proves that all five representatives fail. Completeness of the
sixteen-element stabilizer of the opposite anchor is checked on physical
faces; this establishes pairwise inequivalence under every allowed global
symmetry. \path{ExtremalClassification.lean} joins these results for arbitrary
physical collections.

\path{ExtremalFamilyTheorems.lean} proves the generalized
family as an equivalence: failure holds exactly when the two blocks have
disjoint repeated-colour supports. Four enlarged support patterns require
only 300 Hall witnesses; two uniform allocations prove the converse. The
21-member family and the five representatives reuse this proof.
The face tuples and orbit sizes are in
\path{data/five-colour-extremal.json}; a separate Python audit checks all
202,575 labelled $(4,5,5)$ collections, recovering 840 failures in five
orbits of sizes $120,120,120,240,240$. It also checks all 441 normalized
family distributions (91 failures and 350 solutions).
These finite formal proofs supplement the elementary main-text arguments;
no interval certificates are added or changed.

\paragraph{Complete classification.}
The separate 349-root proof in Section~\ref{sec:classification14} uses
713,099 interval instructions: 228,264 for 133 strictly projected exclusions,
446,427 for 196 identity projections, 14,012 for thirteen core covers and
extension exclusions, and 24,396 for seven terminal enumerations.
\path{CoreExtension.lean} retains the coordinatewise inequality from budget
projection and composes complete core coverage with exclusions under all
original upper bounds. The 710 smaller cores cannot extend to failures;
they are distinct from the 81 classification terminals.
\path{EnumerationCoverage.lean} assembles all 349 roots.
\path{Classification56.lean} connects coverage, representative failures,
symmetry transport and inequivalence to physical copies;
\path{ClassificationSubmission.lean} transfers the result to the independent
comparison model. The endpoint and its shared bridges are audited in
\path{ClassificationAudit.lean}. A separate physical audit checks the three
normal forms and the union of their 11,430 labelled inventories.

\paragraph{Universal collections.} The universal lower bound counts three sources for each repeated colour.
Small kernel-checked geometry relates the bicoloured types to physical sources;
the upper bound checks 75 explicit matchings and transports them to arbitrary
target orientations. The minimum-collection structure in Corollary~\ref{cor:universal-structure}
is proved in \path{UniversalStructure.lean}: the physical supplier argument
reduces to a kernel-checked lemma about three pairs on four vertices, followed
by the graph-theoretic tree criterion. These proofs do not use the interval
certificates.

\subsection{Reproduction}\label{app:reproduction}
The proof artifact is the repository at Git commit
\begin{center}\small\texttt{c4bd4efc20472049b7492589d8c86b573b32e0a0}.\end{center}
The \href{https://github.com/jasondavies/five-colour-cubes/tree/c4bd4efc20472049b7492589d8c86b573b32e0a0}{pinned source tree}
contains the mathematical sources and certificate inputs used here.
The verification extracts accompanying this manuscript identify the frozen
working-tree snapshot checked before that commit. The threshold archive,
\href{https://github.com/jasondavies/five-colour-cubes/blob/c4bd4efc20472049b7492589d8c86b573b32e0a0/data/q5-projected-certificates.tar.gz}{\texttt{q5-projected-certificates.tar.gz}},
has SHA-256
\begin{center}\small\texttt{7df56cc4b252e460c9e3a762b068010b1a894405ae105218f6cea545e9b80467}.\end{center}
The classification also uses three archives, whose exact hashes are retained
in the verification manifests:
\begin{center}\small
\begin{tabular}{l}
\path{data/five-colour-classification-certificates.tar.gz}\\
\path{data/five-colour-classification-projections.tar.gz}\\
\path{data/five-colour-classification-cores.tar.gz}
\end{tabular}
\end{center} The Lean proof sources and certificate
inputs in this manuscript's repository are byte-identical to those in the
pinned commit.

With the pinned toolchain installed, check out that revision and run:
\begin{verbatim}
git clone https://github.com/jasondavies/five-colour-cubes
cd five-colour-cubes
git checkout c4bd4efc20472049b7492589d8c86b573b32e0a0
lake exe cache get
make check-classification-data WORKERS=2
make classification-replay WORKERS=2
make verify-full WORKERS=2
make comparator
\end{verbatim}
The classification commands check the native data and generated sources,
then build all 349 root proofs and audit the physical endpoint.
\texttt{verify-full} checks the threshold audits, all 279 threshold certificate
proofs, unconditional extensions and their axiom reports; building
\path{Solution.lean} also includes the complete classification.
\texttt{comparator} separately compares all sixteen statements and rechecks
the exported dependency closure with both external kernels. The latter requires
\texttt{bwrap} and the pinned toolchain's \texttt{leanexport},
\texttt{leanchecker} and \texttt{nanoda\_bin} executables.
The pinned README and \path{FiveColour/README.md} give prerequisites and tuning.
The shorter \texttt{make check} omits the complete certificate replay.
For verification without Lean, run \texttt{make check-code WORKERS=2}
and \texttt{make check-classification-data WORKERS=2}. These check the
native certificates, independent audits and generated sources; they do not
replace kernel checking.

A fresh checkout must build the proof after obtaining the dependency cache.
Cached reruns validate Lake dependency traces; the external comparison checks
the complete export afresh. Audit declarations are listed in \path{Audit.lean},
\path{ExtensionsAudit.lean}, \path{ClassificationAudit.lean} and the final
threshold replay audit.
Only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} occur;
no \texttt{native\_decide} is used.

The verification record checks every installed dependency's revision and
tracked bytes against its pinned Git tree before and after the run. It also
records source hashes, tool versions, compiler flags and concurrency settings.
Ignored build caches are permitted; modified dependency sources are rejected.

All sixteen statements, shared definitions and permitted axioms passed local
comparison on 9 November 2026, and both NanoDa and Lean's standalone kernel
accepted the complete solution export. The run took 10 hours 32 minutes
48 seconds, using validated Lake artifacts and excluding a fresh project build.
The preceding classification and full-project runs used validated caches;
the external kernels checked the export afresh. These are observed execution
times, not a controlled performance comparison.
No complete cold-build time, aggregate peak memory or disk requirement has
been measured. The retained resource report covers the outer comparison
driver, not all sandboxed subprocesses.
The public provenance extract \path{verification/optimized-comparator.json}
identifies the measured source snapshot by the SHA-256 digest of its manifest of file hashes
and modes, rather than a Git commit:
\begin{center}\small\texttt{940980304874bf067ea978c4a2251381be6cb0fea2cf6ffa0fca7b97303c3f2c}.\end{center}
It also records dependencies, tool identities and settings. Public extracts
omit local paths and process metadata while preserving the original records'
checksums. The same directory retains comparison output, resource measurements
and the preceding successful verification extracts, including
\path{verification/classification.json} and its eight axiom reports.
The source manifest matches the Lean proof sources and certificate inputs
in this manuscript's repository.

\end{document}